\documentclass[11pt]{article}
\pdftrailerid{}
\newcommand{\mapdelim}[2]{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\mapdelim{parenleft}{0028}\mapdelim{parenright}{0029}
\mapdelim{bracketleft}{005B}\mapdelim{bracketright}{005D}
\mapdelim{braceleft}{007B}\mapdelim{braceright}{007D}
\mapdelim{floorleft}{230A}\mapdelim{floorright}{230B}
\mapdelim{ceilingleft}{2308}\mapdelim{ceilingright}{2309}
\mapdelim{slash}{002F}\mapdelim{radical}{221A}
\pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Polylogarithmic updates for two-machine interval scheduling},
  pdfauthor={},pdfcreator={},pdfproducer={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\allowdisplaybreaks[1]
\newcommand{\lean}[1]{{\small\ttfamily\detokenize{#1}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\newcommand{\Z}{\mathbb Z}
\newcommand{\id}{\mathrm{id}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\len}{\operatorname{bits}}

\newcommand{\nxt}[1]{\operatorname{next}_{#1}}
\newcommand{\tip}[1]{\operatorname{tip}_{#1}}
\newcommand{\floorof}[1]{\operatorname{floor}_{#1}}
\newcommand{\gate}{\pi}

\newcommand{\gain}{\operatorname{gain}}
\newcommand{\pre}{\operatorname{pre}}
\newcommand{\cross}{\operatorname{cross}}

\newcommand{\pass}{\operatorname{pass}}
\newcommand{\rel}{\operatorname{rel}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}

\newcommand{\B}{\mathcal B}

\newcommand{\R}{\mathcal R}
\newcommand{\U}{\mathcal U}
\newcommand{\cL}{\mathcal L}
\newcommand{\cH}{\mathcal H}
\newcommand{\blank}{\varnothing}
\newcommand{\softO}{\widetilde O}

\title{Polylogarithmic updates for\\two-machine interval scheduling}
\author{}
\date{\vspace{-1.5em}December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a deterministic online algorithm that maintains the exact
maximum number of intervals schedulable on two identical machines.
With maximum live size $n$, insertions and deletions take
$O(\log^9 n)$ amortized time with quadratic bit charges for integer
arithmetic and $O(\log^8 n)$ with logarithmic arithmetic width.
Peak space and preprocessing are near-linear. A single projection reads the count.
With $s$ live jobs, a separate traversal lists an optimal subset of
size $a$ in $O(1+a\log(2+s/(a+1)))$ worst-case time. No advance
size bound is required.
We lift the two greedy availability times to integers so that their
quotients also record the objective. A marked first trajectory leaves
a monotone scalar action for the other machine. Deleting one job can
change this second action on many distinct old outputs. We show how
to preserve historical actions on just the required inputs, and how
to propagate changes through a maximum with coefficient one on the
number of incoming changes. A Lean 4 proof verifies the answers and
resource bounds for fixed finite programs.
\end{abstract}

\section{Introduction}\label{sec:intro}
If an interval disappears from a one-machine greedy scan, all scans
that took it had the same final finish. They all continued from the
deleted interval. On two machines the other availability can remember
where the scan began. In fact, a single deletion can change arbitrarily
many distinct second outputs even when the first finish is constant.
Our main task is to recover a useful form of the one-machine observation
at every level of a balanced tree.

\subsection{Result}
An occurrence consists of a handle and a half-open interval $[\ell,r)$
with $\ell<r$. Insertions supply a free handle and the two endpoints.
Deletions specify a live handle, which can then be reused. Intervals can
coincide, touch or nest, and all endpoint ties are allowed. The depth
of a collection at $t$ counts occurrences with $\ell\le t<r$.
Write $\OPT$ for the largest cardinality of a subcollection of depth at
most two everywhere. Equivalently, the selected occurrences can be
scheduled without overlap on two machines. We prove this equivalence
in Section~\ref{sec:greedy}. In asymptotic bounds we write
$\log x$ for $\log_2\max\{2,x\}$. For listing $a$ jobs out of $s$ live jobs put
\[
 d(s,a)=1+\fl{\log_2\max\{1,s/(a+1)\}},\qquad
 \Lambda(s,a)=1+a\,d(s,a).
\]

\begin{theorem}\label{thm:main}
There is a deterministic fully dynamic algorithm reporting $\OPT$ at
initialization and after every update. Start with $m$ occurrences in
any order and perform $q$ legal updates. Let $n$ be the maximum number
of live occurrences, including the initial state, and put
$L=2+\fl{\log_2(n+1)}$. For absolute positive constants $k,C_0$
and every integer pricing width $1\le w\le L$, the following are
upper bounds in the model below.
\[
\begin{array}{lr}
\text{initialization including its report} & k(m+1)L^6/w,\\
\text{total work including every report} & k((m+1)L^6+qL^9)/w,\\
\text{peak space charge} & k(n+1)L^9/w .
\end{array}
\]
A count uses one projection and a delivery charge of $16L$. With
$s$ live jobs a separate call can list an optimal subset of $a=\OPT$
occurrences, with their handles and endpoints, using at most
$C_0\Lambda(s,a)$ additional work and temporary space. Both reporting
bounds are worst case. No capacity, future
operation or bound on key ranks is supplied to the programs.
Requests may depend on all earlier answers.
\end{theorem}

We count comparisons and copies of ordered symbols or stable references
at unit cost. Handles and times may use different totally ordered
alphabets. A pointer or a constant-size record costs one unit up to a
constant factor. An integer operation with total operand length
$b$ pays $\max(b,\fl{b^2/w})$, counting at least two bits per operand.
Only this arithmetic price varies with $w$. At $w=1$ the amortized
edit charge is $O(L^9)$, at $w=L$ it is $O(L^8)$.
The programs do not see $w$.
Persistent dictionaries on these integers use binary
tries with explicit traversal charges. We count all allocations by
charging all work in the current arena until it is discarded. The peak
includes simultaneously live old and new arenas. Section~\ref{sec:machine}
specifies the exact costs, including transmission of the input, an edit,
an exported list and the output. Reading a cached count by reference
costs one unit. The $16L$ allows for copying its digits. The theorem
gives no small constant and no worst-case update bound.

In particular, listing after each edit and at initialization costs
at most $C_0\sum_{i=0}^q\Lambda(s_i,a_i)$ extra, where $s_i,a_i$
are the live size and optimum after $i$ edits. We have
$a+1\le\Lambda(s,a)\le 1+a+s$ since $d(s,a)-1\le s/(a+1)$.
Thus the combined peak is at most $k(n+1)L^9/w+C_0(2n+1)$.
The list can have length $n$, even on the first request.

\subsection{Earlier results}
Gawrychowski and Pokorski~\cite{GP} maintain the exact count on any
fixed number of machines. For two machines they follow two greedy paths
up to a common ancestor and precompute transitions on a reduced family
of states in each block. Akiba~\cite{Akiba} uses sparse maps for the
one-machine problem. We use the idea of cumulative versions and the
common old finish after an erasure. The second coordinate requires a
different repair argument. Table~\ref{tab:prior} separates exact and
approximate guarantees.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lclll@{}}
\toprule
Result & Machines & Guarantee & Update & Query\\
\midrule
\cite{GP}, Thm.~3 & 1 & exact & $\softO(N^{1/3})$ & $\softO(N^{1/3})$\\
\cite{Akiba}, Thm.~1.1 & 1 & exact & $O(\log^3 n_0)$ & $O(1)$\\
\cite{CMR}, Thm.~20 & $M$ & $1+\varepsilon$ & $O(M\log n/\varepsilon)$ & $O(\log n)$\\
\cite{GP}, Thm.~18 & 2 & exact & $\softO(\sqrt N)$ & $\softO(\sqrt N)$\\
Theorem~\ref{thm:main}, $w=1$ & 2 & exact & $O(\log^9 n)$ & $1+16L$\\
Theorem~\ref{thm:main}, $w=L$ & 2 & exact & $O(\log^8 n)$ & $1+16L$\\
\bottomrule
\end{tabular}
\caption{Unweighted dynamic scheduling. The bounds of~\cite{CMR}
are worst case. The exact updates and the bounds of~\cite{GP} are
amortized. Our query includes output delivery.}
\label{tab:prior}
\end{table}

The theorem numbers refer to the versions in the bibliography.
In~\cite{GP}, $N$ counts operations. The authors use distinct endpoints
after perturbation and describe size epochs.
In~\cite{Akiba}, $n_0$ is a fixed capacity.
In~\cite{CMR}, the parameter $\varepsilon$ permits approximation.
For a direct comparison with the exact two-machine bound, start empty,
use distinct endpoints and ask for the count after each of $q\ge1$
updates. Then $N=2q$, $n\le q$ and our total is
$O(q\log^9 q)$ even at width one. Our guarantee also applies to arbitrarily long
histories with small peak size.

\subsection{How the proof fits together}
A block of jobs has a first map $F$ and a diagonal second map $G$.
Together they act on arbitrary pairs, including the change in objective.
The truncation $D=\min(F+P,G)$ for a suitable period $P$ has a simple
product rule. It is the upper envelope of the first maps after at most
one erasure. Only when $F$ has a single output modulo $P$ can $D$
lose information. At those vertices we send one special input to the
children. This input depends only on the vertex's own first map, so
a point edit changes requests only on one path and its siblings.

We use a second tree dimension for time. Its logarithmically many
versions differ by batches of insertions and undergo only erasures
between rebuilds. Each vertex stores samples for moving between versions.
Exact second maps would still be too expensive. We keep the newest map
exact for its requested input and let older maps increase in a controlled
way. A pointwise maximum corrects the composition of two child responses.
A new output can win this maximum even when it did not win before.
Section~\ref{sec:credit} accounts for these switches without multiplying
the number of changes at every level. Sections~\ref{sec:cost}
and~\ref{sec:machine} combine the charges, including all changes of
integer labels and all rebuilds.

\section{The greedy state}\label{sec:greedy}
Sort the jobs by nondecreasing finish, breaking ties in any order.
For the moment assume integer keys in $[0,P)$ for a positive integer
$P$. The initial availability times are $0,0$. For general ordered
keys one can use a formal bottom element. Write $x\le y$ for the two
availability times and $c$ for the count. The usual greedy rule
for identical machines~\cite[Section 3]{GP} makes the transition
\begin{equation}\label{eq:greedy}
(x,y,c)\longmapsto
\begin{cases}
(x,r,c+1)& y\le\ell,\\
(y,r,c+1)& x\le\ell<y,\\
(x,y,c)& \ell<x .
\end{cases}
\end{equation}
Thus it uses the latest available machine that can take the job.
The bound $y\le r$ holds before every step.

\begin{lemma}\label{lem:full}
A collection has depth at most two if and only if it can be partitioned
into two chronological lists, with each finish at most every subsequent
start in the same list. On such a collection the greedy scan accepts
every job.
\end{lemma}
\begin{proof}
Two such lists give depth at most two. In the other direction, consider
the accepted prefix up to any step. For every $t<y$ in the time domain
there is a point of depth at least one in $[t,y)$. For every $t<x$
there is a point of depth at least two in $[t,y)$. These assertions
are vacuous initially. The first follows thereafter from the last job
finishing at $y$. When a new job replaces $y$, the second assertion
persists with the same witness. When it replaces $x$, the new smaller
availability is the old $y$. For $t<y$, use the first assertion at
$\max(t,\ell)<y$. Its witness is covered also by the new job.
Rejection preserves both assertions.

At a rejection, the second assertion at $t=\ell$ gives a point of old
depth two below $y\le r$, contradicting depth at most two with the new
job. Thus the scan accepts everything. The jobs assigned to each
machine form the required list.
\end{proof}

\begin{lemma}\label{lem:optimal}
The final count in~\eqref{eq:greedy} is $\OPT$.
\end{lemma}
\begin{proof}
Compare the scan with the same rule on an arbitrary sublist. Just
before each step let the respective states be $(x,y,c)$ and $(u,v,d)$.
We claim
\[
 c\ge d,\qquad
 c=d\ \Longrightarrow\ x\le u,\ y\le v,\qquad
 c=d+1\ \Longrightarrow\ x\le v.
\]
If only the first scan accepts, the only new constraint can arise from
a tie. Its new smaller time is at most $y\le v$. If both accept, their
larger times become $r$. From a tie, when $v\le\ell$ both replace their
larger times, and otherwise the new first smaller time is at most
$y\le v$, the new second smaller time. A lead of one is also preserved.
If only the sublist accepts then $u\le\ell<x$, ruling out a tie.
For a lead of one, $x\le v$ implies $\ell<v$, so the sublist moves to
$(v,r,d+1)$ and $x\le v$, $y\le r$. For a lead of two use $x\le r$.
All remaining cases preserve the inequalities immediately.
The claim holds initially, so Lemma~\ref{lem:full} bounds the size of
every feasible sublist by the full count. The jobs accepted by the full
scan are feasible.
\end{proof}

\head{Example.}
Take $A=[0,3)$, $B=[1,4)$, $C=[2,5)$ and $D=[3,5)$,
in that order. With just $A,B$ the count is two. Inserting $C$ leaves
it at two. Inserting $D$ gives three since $D$ can follow $A$.
Erasing $A$ gives two. Inserting $[0,1)$ with the freed handle gives
three, since it can precede $B$ while $C$ runs on the other machine.
We will use the four-job state again.

\section{A scalar representation of both machines}\label{sec:lifts}
\subsection{Turns and gates}
Call a nondecreasing map $f\colon\Z\to\Z$ a \emph{lift} if
$f(x+P)=f(x)+P$. We use ordinary integer order, even for values with
different numbers of turns. A set of residues is identified with its
periodic extension whenever used for membership. Write $[y]$ for the
residue of $y$ in $[0,P)$. For an integer $b$ let $\langle x\rangle_b$
denote the unique translate of $x$ in $(b-P,b]$.

For $b-P<a\le b$ the gate
\begin{equation}\label{eq:gate}
 \gate_{a,b}(x)=\min\{x,a+P\ceil{(x-b)/P}\}
\end{equation}
collapses every translate of $[a,b]$ to its left endpoint, fixing
the remaining points. It is a lift between $x-P$ (strictly) and $x$.
For a job take $a=r-P$, $b=\ell$. A first input $p$ and a second
input $x$ undergo
\begin{equation}\label{eq:pair}
 p\longmapsto f(p)=\gate_{a,b}(p),\qquad
 x\longmapsto h_p(x)=\gate_{\max\{a,\langle p\rangle_b\},b}(x).
\end{equation}
The marked input $p$ follows the one-machine scan. The other action
depends only on $[p]$. For a block, write $F$ and $H_p$ for the maps
obtained by iterating~\eqref{eq:pair}, always using the current mark.
Both are lifts in their argument, $F(x)\le H_p(x)\le x$, and for
consecutive blocks $A,B$ we have
\begin{equation}\label{eq:prod}
 F_{AB}=F_B F_A,\qquad
 H_{AB,p}=H_{B,F_A(p)}H_{A,p}.
\end{equation}
Juxtaposition of maps denotes composition, the right factor first.

\begin{lemma}\label{lem:quotients}
Suppose both input residues are at most the first finish of the block.
The two output residues, sorted, are the greedy output times.
The count added is the decrease in the sum of the two floor quotients
by $P$.
\end{lemma}
\begin{proof}
Subtract each input's own multiple of $P$ for the single-job calculation.
For $0\le p,x\le r$, if $p\le\ell$, the first output is $r-P$.
The second is $\min(p,x)$ when $x\le\ell$, and $x$ otherwise.
If $p>\ell$ the mark stays at $p$ and the other input undergoes the
ordinary gate, taking $r-P$ exactly when $x\le\ell$. Thus each acceptance
removes one turn in total and has the effect of~\eqref{eq:greedy} on
the sorted pair. The upper bound for the next step follows from finish
order. Translation gives the assertion for arbitrary lifts of the inputs.
\end{proof}

In particular, starting both inputs at zero, the answer is
\begin{equation}\label{eq:answer}
 -\fl{F(0)/P}-\fl{H_0(0)/P}.
\end{equation}
For $A,B,C,D$ in the example, use $P=8$. The lifted pair evolves as
\[
 (0,0)\ \to\ (-5,0)\ \to\ (-5,-4)\ \to\ (-5,-4)\ \to\ (-11,-4).
\]
The two residues are $5,4$. The count is $2+1$.

\subsection{A diagonal for all pairs}
Set $G(x)=H_x(x)$. This single map and $F$ determine every $H_p$.

\begin{lemma}\label{lem:meeting}
For any two inputs,
\[
 H_p(x)=
 \begin{cases}
 F(x)&[F(p)]\ne[F(x)],\\
 G(\min\{x,p+F(x)-F(p)\})&[F(p)]=[F(x)].
 \end{cases}
\]
The map $G$ is a lift. If $F(x)<F(y)$ with distinct residues, then
$G(x)\le F(y)$.
\end{lemma}
\begin{proof}
Two first trajectories with distinct final residues have distinct
residues at every earlier step. A marked single-job gate can differ
from the ordinary gate on the other trajectory only if both ordinary
images have the same residue. This proves the first case by induction.

For equality of the lifted first outputs, take the lower input $u$
and the higher $v$. If $u<v$, consider the first gate merging their
ordinary trajectories. Immediately before it let their values be
$s<t$. They have distinct residues, since unequal translates stay
unequal translates. For the prefix, the diagonal at $u$ lies in $[s,t]$
by $F\le H_u$ and $H_u(u)\le H_u(v)=t$. Both $s,t$ lie in one closed
collapse interval. Marking $s$ sends every input in $[s,t]$ to $s$,
and marking $t$ leaves $s$ fixed. Thus either marking and the double
start at $u$ give the same pair after this gate, and hence thereafter.
Equality at the start is immediate. For equal residues at the end,
translate $p$ by $F(x)-F(p)$ to reduce to equality of lifted outputs.

The diagonal commutes with translation by $P$. For $x\le y$ with
distinct final residues, $G(x)\le H_x(y)=F(y)\le G(y)$.
For equal residues set $d=F(y)-F(x)\ge0$. If $x+d\le y$, the
equal-output case gives $G(x)+d=H_y(x+d)\le G(y)$.
Otherwise $H_x(y)=G(y)$ and monotonicity of $H_x$ suffices.
\end{proof}

\subsection{A table for a block}
There is a direct way to summarize the whole two-input action. This
also illustrates the difference between composing blocks and maintaining
the product under edits.

\begin{corollary}\label{cor:table}
For $m$ jobs, $4m+1$ triples of integers suffice to apply the lifted
action to any input pair. The tables of two consecutive blocks
determine the table of their concatenation.
\end{corollary}
\begin{proof}
Keep the triple $(u,F(u),G(u))$ at $u=0$ and at $e,e+1$ for
each occurrence of an endpoint $e$. Retain repeated cuts and allow
$P$ as a cut. For $0\le x<P$, take the largest cut $u\le x$.
For either map $f$ with stored value $y=f(u)$, use
\[
 f(x)=
 \begin{cases}
 y+x-u&[y]=u,\\
 y&[y]\ne u .
 \end{cases}
\]
To see this, suppose $u<x$. There is no endpoint in $[u,x]$, since
a cut at the endpoint or at its successor would contradict the choice
of $u$. For $u\le z\le x$ let $M_z$ send $[u,x]$ to $z$, do the
same on all translates by multiples of $P$ and fix all other points.
This lift commutes with each job of~\eqref{eq:pair} when applied to
both coordinates. Indeed it fixes $r-P$ and preserves minima and
maxima. Moving an input $v$ to $M_z(v)$ preserves the multiple
$v-\langle v\rangle_\ell$ of $P$, since no collapsed interval
straddles a translate of $\ell$. Thus it also commutes with the
operation $v\mapsto\langle v\rangle_\ell$. Use
$\gate_{a,b}(v)=\min\{a,\langle v\rangle_b\}+v-\langle v\rangle_b$.
Consequently $f(z)=M_z(f(u))$. Taking $z=u$ shows that if
$[y]\in[u,x]$ then $[y]=u$. Taking $z=x$ proves the formula.
Translate to read at arbitrary arguments. Two reads now suffice
by Lemma~\ref{lem:meeting}. Lemma~\ref{lem:quotients} recovers
the objective offset for a compatible greedy input.

For a join keep one initial zero and the endpoint cuts from both
blocks. At a cut $x$ set $p=F_A(x)$, $q=G_A(x)$,
$u=F_B(p)$ and $v=F_B(q)$. Then $F_{AB}(x)=u$ and
\[
 G_{AB}(x)=
 \begin{cases}
 v &[u]\ne[v],\\
 \min\{G_B(q),G_B(p)+v-u\}&[u]=[v].
 \end{cases}
\]
This is~\eqref{eq:prod} and Lemma~\ref{lem:meeting}, using
monotonicity and translation by $v-u$ in the second case.
\end{proof}

With sorted tables a join takes a linear number of scalar operations.
Merge the cuts and scan $A$ for $p,q$. Each of these two argument
sequences is nondecreasing and spans at most one turn. Each can
therefore read $B$ with a forward scan and at most one restart.
Values here have $O(\log P+\log m)$ bits for $m$ jobs in
the combined block, since each job moves an input by at most $P$.
The following example of a large change will explain why we avoid
recomputing such tables after an edit.

\subsection{The one-erasure envelope}
The diagonal need not fit within one turn above $F$. Define
\begin{equation}\label{eq:duo}
 D(x)=\min\{F(x)+P,G(x)\}.
\end{equation}
We always have the \emph{gap property}
\begin{equation}\label{eq:gap}
 F\le D,\qquad F(x)<F(y)\ \Longrightarrow\ D(x)\le F(y).
\end{equation}
For distinct residues this is Lemma~\ref{lem:meeting}, and for equal
residues the larger output is at least a turn higher. If $F$ has at
least two output residues then $D=G$. Indeed there is an attained value
strictly between $F(x)$ and $F(x)+P$ for each $x$.

\begin{lemma}\label{lem:duo}
The map $D$ is the pointwise maximum of the first maps obtained by
omitting at most one job. If the left block has pair $(a,b)=(F_A,D_A)$
and the right has $(c,d)=(F_B,D_B)$, the product is
\[
 F=ca,\qquad D=\max\{cb,da\}.
\]
For a singleton the pair is its gate and the identity.
\end{lemma}
\begin{proof}
For a single gate $f=\gate_{a,b}$, let $h_p$ be as
in~\eqref{eq:pair}. For $p\le x$,
\begin{equation}\label{eq:singleD}
 \min\{f(p)+P,h_p(x)\}=\max\{p,f(\min\{x,p+P\})\}.
\end{equation}
Translate both inputs so $b-P<p\le b$. If $p\le a$ then $f(p)=p$
and $h_p=f$, which proves the identity by monotonicity.
If $p>a$, both sides equal $p$ up to $x=b$, then
$\min\{x,a+P\}$ up to $x=p+P$, then $a+P$ thereafter.

Apply~\eqref{eq:singleD} to the prefix values $p=F(u)$, $x=G(u)$.
Appending a job changes $D(u)$ to $\max\{F(u),f(D(u))\}$, corresponding
to skipping this job or keeping it. The empty maps are identities.
Monotonicity allows the finite maximum to pass through a first map,
giving the interpretation and the product formula.
\end{proof}

\head{Why the envelope alone is insufficient.}
For an integer $m\ge2$ take $P=5m+6$ and the following jobs in order,
with each family indexed by $0\le i<m$.
\begin{align*}
 &[m,m+1),\quad [i,m+2+i),\quad
 \text{optionally }[m+1,2m+2),\\
 &[2m+2,2m+3),\quad [m+2+i,2m+4+i).
\end{align*}
Write $\delta=1$ when the optional job is present and $0$ otherwise.
For $0\le x<m$ the double start at $x$ gives
\[
 F(x)=2m+3-(2+\delta)P,\qquad
 G(x)=2m+4+\delta x-2P .
\]
Indeed the first family leaves the two times $m+1,m+2+x$. The optional
job moves the first time to $2m+2$. The next job consumes the later
time, leaving $m+1$ without the option and $m+2+x$ with it. These
choose respectively the first and the $x$th job (numbered from zero)
in the last family. Deletion therefore changes $m-1$ distinct old
diagonal values on just one first fiber. The truncated value when
$\delta=1$ is constant there. A repair strategy that explicitly lists
every changed old diagonal output would already be too expensive.

\section{Which second map to maintain}\label{sec:space}
\subsection{Lifts and queries}
All maps in this section are lifts. Define the right adjoint, last
point of a fiber, preceding attained value and strict successor by
\begin{align*}
 f^*(y)&=\max\{x:f(x)\le y\},&
 \tip f(x)&=f^*(f(x)),\\
 \floorof f(y)&=f(f^*(y)),&
 \nxt f(y)&=f(f^*(y)+1).
\end{align*}
The adjoint exists by translation and satisfies $x\le f^*(y)$
exactly when $f(x)\le y$. It is itself a lift, with
$(f^*)^*(x)=f(x+1)-1$. In particular a nonempty fiber is the integer
interval $[f^*(y-1)+1,f^*(y)]$ of length at most $P$.
The algorithm implements adjoints directly. In particular
$(gf)^*=f^*g^*$, the adjoint of a maximum is the minimum of the
adjoints and conversely, by the threshold characterization.

\subsection{Local requests}
Use a complete binary tree in finish order, with at most one job per
leaf. Empty subtrees will require no initial storage. For the exact
choice of addresses see Section~\ref{sec:labels}. A request to a
vertex is either a residue $p$, asking for $H_p$ of its block, or
$\bot$, asking for $F$. The root always receives zero.

Call $F$ \emph{synchronized} if it has only one output residue.
One test suffices,
\[
 [\nxt F(F(0))]=[F(0)].
\]
Indeed the next output is at most $F(0)+P$, so equality of residues
forces a gap of one full turn. Either factor of a product being
synchronized implies that the product is synchronized.

At an internal vertex choose $q=\tip F(0)$ if $F$ is synchronized
and $q=\bot$ otherwise. Send $[q]$ to the left child and
$[a(q)]$ to the right, where $a$ is the first map of the left child.
If $q=\bot$, send $\bot$ to both. Thus every synchronized vertex
receives an actual request. The choice sent down depends only on the
jobs in the vertex. It is independent of the request to that vertex.

Write $U,V$ for the responses of the children. Put $T=VU$, or $T=F$
at a leaf. For a set $S$ of active output residues define
\begin{align}
 Q_S(x)&=\begin{cases}D(x)&[F(x)]\in S,\\ F(x)&\text{otherwise},\end{cases}
 &
 C_p&=\begin{cases}
 \gate_{p,\tip F(p)}&p\ne\bot,\\
 \id&p=\bot .
 \end{cases} \label{eq:mask}\\
 W&=\max(T,Q_S)\,C_p .\label{eq:light}
\end{align}
Here and below the maximum of maps is pointwise. By~\eqref{eq:gap},
$Q_S$ is a lift for \emph{every} $S$. The gate is defined since
$p\le\tip F(p)<p+P$. It preserves $F$ and only changes inputs in
the translates of the fiber of $p$. On the fiber with output $F(x)$
congruent to $F(p)$, it sends $x$ to $\min\{x,p+F(x)-F(p)\}$.

\begin{lemma}\label{lem:exact}
For a vertex receiving $p$, take $S=\{[F(p)]\}$ if $p\ne\bot$,
and $S=\blank$ otherwise. Given exact responses to its two outgoing
requests,~\eqref{eq:light} is the exact response to $p$.
\end{lemma}
\begin{proof}
If $F$ is unsynchronized then $T=F$ and $D=G$. If the vertex is a
leaf, $T=F$ and again $D=G$, since $F(x)>x-P$ and $G(x)\le x$.
In either case apply Lemma~\ref{lem:meeting} using the formula for
$C_p$. At a synchronized internal vertex,~\eqref{eq:prod} gives
$T=H_q$. Every first fiber is a translate of the fiber ending at $q$,
so Lemma~\ref{lem:meeting} gives $H_q=G$ everywhere. Here $D\le G$
and $p\ne\bot$, so $W=G C_p=H_p$.
\end{proof}

A point change affects first maps only on one path. Only children
of vertices on this path can receive different requests. Hence a
request alone can require work at an off-path sibling, with no further
propagation of the request. Section~\ref{sec:first} shows how to read the required
first maps on descent from unaffected old subtrees. All repairs
proceed from the children up.

\subsection{A row of versions at each vertex}\label{sec:row}
One integer edit assigns a job at an address or clears that address.
It may overwrite an occupied leaf, clear an empty leaf or repeat a write.
Slot $0$ is a permanent empty sentinel with identity maps. Slot $1$
is the initial collection. After $t$ edits the other slots correspond
to the set bits of $t$, in decreasing order of bit index. A bit of
rank $e$ represents $2^e$ consecutive edits. These batches partition
the history from left to right. Every positive slot is a cumulative
version through the end of its batch, with all addresses written
subsequently erased. Thus the visible collections increase along a
row and the last is current.

For an edit, keep the baseline and the digits above the trailing ones,
say slots $1,\dots,k$. Erase the address from all kept versions.
Discard the other digits and give the new slot $k+1$ the updated
current collection. It represents the swallowed suffix together with
the new singleton, at the rank given by the binary carry. At a vertex
we use the restriction of each version to its subtree.

For example, from empty, write $A,B,C,D$ of Section~\ref{sec:greedy}
at distinct addresses, then erase $A$. The two batches now have
sizes four and one. The older version has lost $A$ because of the
later write to its address. Both versions show $B,C,D$. If the sixth
edit replaces $B$ by $B'$ at the same address, the size-four batch
survives, showing $C,D$. The new size-two batch absorbs the fifth
edit and its cumulative version shows $B',C,D$.

A vertex is touched directly if it is on the edited path or is a
child of a vertex on the path. The baseline touches every vertex
containing a job at initialization. A batch touches a vertex if any
of its edits does. The row is stored only up to the last positive slot
whose batch touches the vertex. If there is none, the row is absent.
All later slots copy the last stored state, or the sentinel if absent,
with empty difference tables. We call the last such state and its
copies \emph{fresh}. Other positive slots are \emph{historical}.
The distinction is local to the vertex.

Visit a vertex if it is touched directly or its stored length exceeds
$k$. In the latter case some swallowed batch touched it. The visit
condition propagates to ancestors, so the traversal can stop at the
first failed test. At a visit all kept positive slots become historical,
even those previously implicit, and the new slot is fresh. Without a
visit the current jobs and request are unchanged and the copy convention
continues to apply. Thus an untouched region can be skipped even on a carry.
The number of visits on a single edit can still be large.

\head{The information at a slot.}
The first two maps $F,D$ are always exact for its visible jobs.
A fresh slot has the response of Lemma~\ref{lem:exact}. An untouched
empty vertex may simply use the identity with no request or labels.
A historical slot has the same formula~\eqref{eq:light}, with the
clamp removed ($p=\bot$), child responses for that slot and a growing
set $S$. Its response need not be an exact marked action. We require
two directions of monotonicity.
\begin{itemize}
\item Within a row, each of $F,D,W$ is pointwise nonincreasing as we
move to younger versions.
\item On a kept slot, each map is pointwise nondecreasing during
an edit.
\end{itemize}
We will maintain sparse certificates for both comparisons and show
that the total number of changes that must be communicated is small.
The intentional freedom in historical $W$ is essential for the second
direction.

\section{Sampling a moving map}\label{sec:samples}
We give the common algorithm for all the tables. Sets in this section
are stored in one period only. For a lift $f$ and a residue set $A$,
write $f[A]=\{[f(x)]:x\in A\}$. In formulas involving sets all images
and memberships are interpreted modulo $P$. Scalar inequalities and
function values always use the full integers.

\subsection{Overlay queries}
To sample $f$ on $A$, store for each $y\in f[A]$ the least integer
$\pre_{f,A}(y)$ with $f(x)=y$ and $[x]\in A$. Extend keys and values
together by translations. To compute one entry, find the first element
of the periodic extension of $A$ at least $f^*(y-1)+1$ and check that
it is at most $f^*(y)$. A successor in a periodic set is one ordinary
successor and possibly a wrap to its first key. Emptiness is checked
separately.

Suppose $v(x)\le b(x)$, and $v(x)<b(x)$ implies $[v(x)]\in A$.
A sample of $v^*$ on $A$ suffices to evaluate $v$ given $b$. Look up
the first sampled image $z\ge x$ in the periodic extension and return
\begin{equation}\label{eq:overlay}
 \min\{b(x),\pre_{v^*,A}(z)\},
\end{equation}
using just $b(x)$ for an empty sample. The second argument of the
minimum is the least allowed threshold $y$ with $v^*(y)\ge x$, or
equivalently $y\ge v(x)$. It is exact whenever required.
We call~\eqref{eq:overlay} an overlay. The fallback $b$ need not be a
lift. Samples at successive slots will be read by one pass from
the identity, with no spatial recursion.

\subsection{Repairs and image gains}
For a change $f\to f'$ and $A\subseteq A'$ write
\[
 I=f[A],\quad I'=f'[A'],\quad
 \gain(f,A)=I'\setminus I,\qquad \Delta |I|=|I'|-|I|.
\]
The changes are understood from context. A set $E$ \emph{covers}
the motion on $A$ if $f(x)\ne f'(x)$ with $[x]\in A$ implies
$[f(x)]\in E$. A global cover imposes no restriction on $x$.
For a pointwise rise, we call the actual old output residues where
a rise occurs the \emph{releases}. A cover can be larger.

\begin{lemma}[Sample repair]\label{lem:repair}
Given a cover $E$ of the motion on $A$, ordered access to both domains,
the additions $A'\setminus A$ and point queries to both maps, we can obtain the exact gains and
repair the sample. Apart from the additions, the number of iterations
of the plateau scans, including one termination test per plateau, is
at most $\Delta|I|+5|E|$. All work takes a constant times
\[
 1+|A'\setminus A|+\Delta|I|+5|E|
\]
operations on sets and lifts, allowing adjoint queries. Exact gains
can be obtained without storing the old sample.
\end{lemma}
\begin{proof}
For each $w\in E$ use its representative in $[0,P)$ and form the old
fiber $[l,r]=[f^*(w-1)+1,f^*(w)]$. Enumerate the distinct lifted
$f'$-values on the periodic $A'$ there. Starting from the first
eligible $x\ge l$, output $y=f'(x)$ and jump to the first eligible
$x\ge (f')^*(y)+1$. Stop on passing $r$ or on an empty domain.
Put the residues enumerated, $E$ itself, and $f'[A'\setminus A]$
on a list. Outside this list, the sets of preimages on the domains
are unchanged. Indeed a changed old input has its old image in $E$
and its new image in a scan. Every new input was included separately.
At each listed residue recompute the old and new least preimages to
decide gain, insertion, replacement or removal. Deduplicate using an
ordered set.

It remains to bound repeated work \emph{before} deduplication.
On a nonempty old fiber allow its two endpoint values $f'(l),f'(r)$
for free in this count. For any strictly interior value $y$ enumerated,
its whole new lifted fiber lies in $[l,r]$. If $[y]\in I$, choose
an old preimage of $y$ in the periodic $A$. Either it changed, giving
$[y]\in E$, or it still maps to $y$, giving $y=w$. Hence $[y]$ is
a gain or belongs to $E$. It can be charged only in the scan for
$[f((f')^*(y))]$. Interior values on this fiber have distinct
residues since $f'(r)-f'(l)\le P$. The total number of iterations
is at most $|\gain(f,A)|+4|E|$. Finally $I\setminus I'\subseteq E$
because the domain grows, so $|\gain(f,A)|\le\Delta|I|+|E|$.
\end{proof}

\head{Example of a repair.}
Erase job $A$ from our four jobs and take the entire period as the
sample domain. The values at $0,\ldots,7$ are
\[
\begin{aligned}
 F  &:\quad -11,\ -4,\ -3,\ -3,\ -3,\ -3,\ -3,\ -3,\\
 F' &:\quad  -4,\ -4,\ -3,\ -3,\ \phantom{-}4,\ \phantom{-}4,\
                  \phantom{-}4,\ \phantom{-}4.
\end{aligned}
\]
Five inputs change, all with old output residue $5$. At the old
lifted fiber $[10,16]$ of $5$ the scan finds the two new values
$5,12$. It recomputes the sample entries for residues $5,4$.
Neither is gained or lost, but the least preimage of $4$ moves
from $9$ to $4$.

\head{Rules for forming covers.}
If $f,g$ have global covers $K,J$, a cover for $gf$ is
$J\cup g[K]$, using the old outer map. For a pointwise rise of $f$,
a cover for the change of $f^*$ is $f^*[K]$. In fact if the adjoint
retreats at $y$, $x=f^*(y)$ must rise under $f$, and $x=f^*(f(x))$.
Thus $\floorof f$ costs at most $2|K|$ cover entries. Fixed translations
have empty covers. These rules apply even when later compositions of
the maps move in both directions.

\head{Growing receivers.}
Suppose a stored set already contains $f[A]$ and must now contain
$f'[A']$ while retaining all old entries. It suffices to send the
gains, charged by Lemma~\ref{lem:repair}. Direct inclusion of another
growing set takes only its additions. At birth, build a union from
its sources in full. Each projected source has its own image size in
the analysis, even if the stored sets overlap. This convention avoids
an erroneous charge to the size of a union for repeated equal
contributions.

\section{Certificates for the first two maps}\label{sec:duocert}
Two comparisons use exactly the same rule. The lower maps in a
comparison are either those of a younger version or those before an
erasure. The upper maps are those of its predecessor or those after
the erasure. Bars will denote the upper maps, independently of which
comparison is made.

\begin{definition}\label{def:book}
A certificate $\B=(K,O,J)$ for $(F,D)\le(\bar F,\bar D)$ consists
of three residue sets. Besides the pointwise inequalities, it asserts
the following implications at every argument, suppressed below.
\begin{align}
 F<\bar F&\ \Longrightarrow\ F\in K, \label{eq:shift}\\
 D<\bar D&\ \Longrightarrow\ F\in K\text{ or }D\in K,\label{eq:touch}\\
 F<\bar F<D&\ \Longrightarrow\ \bar F\in O,\label{eq:inner}\\
 D<\bar D,\ D\ne\bar F&\ \Longrightarrow\ D\in J.\label{eq:extra}
\end{align}
Write $\U(\B)=K\cup O\cup J$, $\mathcal I(\B)=K\cup O$ and $|\B|=|K|+|O|+|J|$.
\end{definition}

The first implication alone gives the overlay for $F$ using $K$.
The main issue is that a changing $D$ can equal $\bar F$ on a large
set of different outputs. Use the fallback
\begin{equation}\label{eq:fallback}
 b(x)=
 \begin{cases}
 \bar F(x)&F(x)<\bar F(x)\text{ and }\bar F(x)\notin O,\\
 \bar D(x)&\text{otherwise}.
 \end{cases}
\end{equation}
It dominates $D$ by~\eqref{eq:inner}. For $D\notin\U(\B)$ we have
$b=D$. Indeed if $D=\bar D$ this follows from $D\le b\le\bar D$.
Otherwise~\eqref{eq:extra} forces $D=\bar F$ and~\eqref{eq:touch}
forces $F\in K$, whence $F<\bar F$ and $\bar F\notin O$.
Thus~\eqref{eq:overlay} applies with a sample of $D^*$ on $\U(\B)$.
The set $O$ prevents an incorrect switch of fallback.

\head{Reading in reverse.}
We store each sampled pair $z\mapsto x=\pre_{v^*,A}(z)$ also as
$-x\mapsto-z$, normalizing by a common multiple of $P$. The least
preimages of distinct outputs are distinct. A successor at $-y$
therefore gives, after negation, the largest $v^*(x)$ for $x\le y$
in the periodic domain. Write $M(v,A,y,t)$ for the maximum of this
value and $t$, returning $t$ on an empty domain. On a repair delete
the old reversed pairs for all dirty entries before installing the
new ones. This costs a constant number of additional operations per
entry, including when just the preimage changed.

Given $u=\bar F^*(y)$, $v=\bar D^*(y)$ and $z=\bar F(u)$, evaluate
\[
 u'=M(F,K,y,u),\qquad
 v_0=\begin{cases}
 v&z\in O,\\
 \min\{u,M(F,K,z-1,v)\}&z\notin O,
 \end{cases}
 \quad v'=M(D,\U(\B),y,v_0).
\]
Then $u'=F^*(y)$ by~\eqref{eq:shift}. Similarly $v'=D^*(y)$, as
we now verify. On $(v,u]$, $\bar F$ is constant at $z$, since
a later increase would give $\bar D\le z\le y$ at the earlier
point by the gap property. On $(v,v_0]$ we have $F<z$ and $z\notin O$,
so $D\le z$ by~\eqref{eq:inner}. Thus $v_0$ is safe. Conversely any
$t>v$ with $D(t)\le y$ and $D(t)\notin\U(\B)$ must have
$F(t)\in K$ and $F(t)<D(t)=\bar F(t)$ by the fallback argument.
Hence $t\le u$, $D(t)=z\notin O$ and $t\le v_0$. Every other
improvement is sampled. To continue the pass recover $F(u')$
with the forward overlay, using default $z$ if $u'=u$, and $y$
otherwise. In the latter case $\bar F(u')>y\ge F(u')$ forces
sampling. The reverse update for $W$ uses $M$ exactly as for $F$.
Thus one pass through the row suffices in either direction.

\subsection{Product rule}
Let $(a,b),(c,d)$ be the lower pairs at the left and right children,
and use bars for their upper counterparts. Use subscripts $l,r$ on
child sets. Define two projections
\[
 t_c(z)=\floorof a(c^*(z)),\qquad e_a(z)=\floorof a(z-1).
\]
In $t_{\bar c}$ we still use the \emph{lower} $a$.
A product certificate is given by the following unions, which can be
enlarged arbitrarily.
\begin{align}
 K&=c[K_l]\cup K_r,\label{eq:K}\\
 O&=\bar c[O_l]\cup O_r\cup(\bar c\,t_c)[K_r],\label{eq:O}\\
 J&=c[J_l]\cup J_r\cup d[K_l]\cup(d\,e_a)[K_l]\notag\\
  &\hspace{1.3em}{}\cup(d\,t_{\bar c})[K_r]\cup(d\,t_{\bar c})[O_r]\cup K_r .
 \label{eq:J}
\end{align}
At a single job compared with an empty leaf use $K=\{[r-P]\}$ and
$O=J=\blank$. Its lower $D$ is the identity, so these sets suffice.
Equal leaves permit the empty certificate.

\begin{lemma}\label{lem:book}
Equations~\eqref{eq:K}--\eqref{eq:J} satisfy
Definition~\ref{def:book} for the products.
\end{lemma}
\begin{proof}
Fix $x$, and put $u=a(x)$, $v=b(x)$ with corresponding barred
values. Thus $u\le v$,
$F=c(u)$ and $D=\max(c(v),d(u))$.
By the gap property there is no output of $a$ strictly between $u$
and $v$. Consequently
\[
 u<v\ \Longrightarrow\ e_a(v)=u,\qquad
 c(u)<c(v)\ \Longrightarrow\ t_c(c(u))=u.
\]
The second assertion follows because $u\le c^*(c(u))<v$, and holds
also with $\bar c$ instead of $c$. Also $c(v)<d(u)$ implies
$c(v)=c(u)$, by the gap property for the right child.

The two product inequalities follow by monotonicity. If $F<\bar F$,
either $u<\bar u$ or $c(u)<\bar c(u)$, giving~\eqref{eq:shift}.
Suppose $D<\bar D$ and $F\notin K$. Then $u=\bar u$,
$c(u)=\bar c(u)$ and $u\notin K_l$.
If $c(v)<\bar c(\bar v)$, either $c(v)<\bar c(v)$ or $v<\bar v$.
In the latter case~\eqref{eq:touch} at the left child gives $v\in K_l$.
Both cases give $c(v)\in K$. Since $c(v)<d(u)$ would imply
$c(v)=F$, we have $D=c(v)\in K$. Otherwise $c(v)=\bar c(\bar v)$
and $\bar d(u)>D$. If $\bar c(u)<\bar c(\bar v)$, the upper gap
property gives $\bar d(u)\le\bar c(\bar v)$, impossible. Thus
$c(v)=c(u)$, $D=d(u)$, and~\eqref{eq:touch} at the right child gives
$D\in K_r$. This proves~\eqref{eq:touch}.

For~\eqref{eq:inner}, suppose $F<\bar F<D$. If $\bar F<d(u)$ then
$c(\bar u)=c(u)$ by the gap property, so
$c(\bar u)<\bar c(\bar u)<d(\bar u)$ and $\bar F\in O_r$.
Otherwise $\bar F<c(v)$, whence $\bar u<v$. If $u<\bar u$ we get
$\bar u\in O_l$. If $u=\bar u$ then $c(u)\in K_r$ and
$t_c(c(u))=u$. Either way~\eqref{eq:O} includes $\bar F$.

For~\eqref{eq:extra}, suppose $D<\bar D$ and $D\ne\bar F$.
First take $D=c(v)$. A rise of $c$ at $v$ puts $D$ in $K_r$.
Otherwise $D=\bar c(v)$, so $v\ne\bar u$. If $v<\bar v$ then
$v\in J_l$. If $v=\bar v$, we have
$\bar F<\bar c(\bar v)=D$ and $\bar d(\bar u)\le D$, contradicting
the rise of $D$.

It remains that $D=d(u)>c(v)=c(u)$. If $u<\bar u$, use $d[K_l]$.
If $u=\bar u$ and $d(u)<\bar d(u)$, use $J_r$.
Now assume $u=\bar u$ and $d(u)=\bar d(u)$. We have
$\bar F<D<\bar c(\bar v)$. If $v<\bar v$, the left child gives
$u\in K_l$ or $v\in K_l$. Either $d[K_l]$ or $(d\,e_a)[K_l]$
suffices, since $e_a(v)=u$ when $u<v$.
Finally let $v=\bar v$. Then $t_{\bar c}(\bar F)=u$.
If $F<\bar F$, the right child gives $\bar F\in O_r$. Otherwise
$\bar F=c(v)<\bar c(v)$ gives $\bar F\in K_r$.
The last projected terms of~\eqref{eq:J} cover both cases.
\end{proof}

\subsection{Paired repairs}\label{sec:paired}
During a repair let the bars mean the post-erasure values, and let
$A$ grow to $A'$. Define
\[
 E_0=\U(\B)\cup\nxt F[K].
\]
This notation uses the old $F$. The following observation accounts
for a changing $D$ outside $K\cup J$
\begin{equation}\label{eq:exception}
 D(x)<\bar D(x),\ D(x)\notin K\cup J
 \ \Longrightarrow\ F(x)<\bar F(x)=D(x).
\end{equation}
This follows from~\eqref{eq:touch} and~\eqref{eq:extra}.
Moreover, if $F(x)<\bar F(x)\le D(x)$ and $\bar F(x)$ is an old
$F$-output, then $\bar F(x)=\nxt F(F(x))\in\nxt F[K]$ by the gap
property. Attainment of a residue suffices by translation.

\begin{lemma}\label{lem:paired}
The following sets cover the indicated motions on $A$.
\begin{enumerate}
\item If $h\to h'$ has global cover $B$, a cover for $Dh\to\bar D h'$ is
\[
 E_0\cup D[B]\cup\gain(Fh,A).
\]
The gain compares $Fh$ with $\bar Fh'$.
\item A cover for $D^*\to\bar D^*$ is
\[
 D^*[\U(\B)]\cup F^*[K]\cup
 (z\mapsto\bar F^*(z-1))[O]\cup\gain(F^*,A).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case a change of $h$ uses $D[B]$. For unchanged input
$u=h(x)=h'(x)$ use~\eqref{eq:exception}. If $\bar F(u)=D(u)$
is not already an old sampled first output it is a gain. If it is,
the successor observation applies.

For the second case suppose the adjoint retreats at $y\in A$.
Put $z=D^*(y)$, so $D(z)\le y<\bar D(z)$ and $D^*(D(z))=z$.
If $D(z)\in\U(\B)$ we are done. Otherwise
$F(z)<\bar F(z)=D(z)$. If $F(z)<F(z+1)$, then
$z=F^*(F(z))\in F^*[K]$. Assume $F(z+1)=F(z)$.
If $\bar F(z+1)\le y$ we have
\[
 F(z+1)<\bar F(z+1)\le y<D(z+1).
\]
Thus $\bar F(z+1)\in O$, and it differs from $\bar F(z)=D(z)\notin O$.
Hence $z=\bar F^*(\bar F(z+1)-1)$. In the remaining case
$z=\bar F^*(y)$. It cannot have been an output of $F^*$, since
$F(z+1)=F(z)$. This is an adjoint image gain.
\end{proof}

\head{Cost of pairing.}
Use Lemma~\ref{lem:repair} first on the ordinary image, then on the
second using Lemma~\ref{lem:paired}. In both cases let $I_1,I_2$ be
the two sampled images, $C=|\B|+|B|$ (take $B=\blank$ for adjoints).
The first cover has size at most $C$, the second at most
$2C+|\gain_1|$. The first gain has size at most $\Delta|I_1|+C$.
Thus the sum of scan iterations is at most
$\Delta |I_2|+6\Delta|I_1|+20C$.
We may use the larger nonnegative budget
\begin{equation}\label{eq:paired-cost}
 \Delta\bigl(|I_2|+10|I_1|\bigr)+60C
\end{equation}
since $\Delta|I_1|\ge-C$. It also pays for the cover lists and gains
up to a constant factor. Add $1+|A'\setminus A|$ for the domain
updates. Importantly, the receiving set for a second image need only
receive the second gains. The auxiliary first image in the charge
can be counted without storing it. This accounts for all projections
in~\eqref{eq:K}--\eqref{eq:J}, using the covers for compositions
and adjoints from Section~\ref{sec:samples}. In~\eqref{eq:O}
and~\eqref{eq:J}, the other right map $\bar c$ comes from the
preceding temporal slot. For incremental maintenance its own erasure
certificate supplies its motion cover.

\section{Historical responses}\label{sec:history}
We now specify the third coordinate. At each vertex use $F,D,T,Q_S,W$
as in Section~\ref{sec:space}. We refer to $T$ as the raw response.
All sets described below store residues. The notation $f[p]$ for a
request means $\{[f(p)]\}$, or $\blank$ for $p=\bot$.

\subsection{Three comparison sets}
For $u\ge F$ keep sets $(X,Y,Z)$ satisfying
\begin{equation}\label{eq:tags}
 F<u\ \Longrightarrow\ F\in X,\qquad
 D<u\ \Longrightarrow\ D\in Y,\qquad
 F<u<D\ \Longrightarrow\ u\in Z .
\end{equation}
Enlarging the sets is harmless. We use one triple for $T$ and a
second, \emph{public} triple for $W$, which the parent can read.

\begin{lemma}\label{lem:tags}
For $T=VU$, let the public triples of the children carry subscripts
$l,r$. Valid sets for~\eqref{eq:tags} with $u=T$ are
\begin{align}
 X_0&=c[X_l]\cup X_r, \label{eq:taglow}\\
 Y_0&=c[Y_l]\cup Y_r\cup d[X_l]\cup X_r,\label{eq:taghigh}\\
 Z_0&=V[Z_l]\cup Z_r\cup(Vt_c)[X_0].\label{eq:tagmid}
\end{align}
For a fresh exact response to $p$ the public triple can be
$(F[p],F[p],W[p])$.
\end{lemma}
\begin{proof}
Use $u=a(x)$, $v=b(x)$ and $s=U(x)\ge u$.
If $c(u)<V(s)$ then $s>u$ or $c(u)<V(u)$, giving the first set.
If $D<V(s)$ and $D=d(u)$, use $Y_r$ for $s=u$ and $d[X_l]$ for
$s>u$. If $D=c(v)$, use $c[Y_l]$ for $s>v$ and $X_r$ otherwise,
since then $c(v)<V(v)$.

Now suppose $c(u)<V(s)<D$. If $V(s)<d(u)$, the gap property forces
$c(s)=c(u)$, so $c(s)<V(s)<d(s)$ and $V(s)\in Z_r$. Otherwise
$V(s)<c(v)$, hence $s<v$. Use $V[Z_l]$ for $s>u$. For $s=u$ we
have $t_c(c(u))=u$ and $c(u)\in X_0$, giving the last term.

For a fresh response with $p=\bot$ all implications are vacuous.
Otherwise Lemma~\ref{lem:meeting} gives $W\le G$ and $W>F$ only on
the marked output residue. If $W>D$, then $D=F+P$ has this same
residue. If $F<W<D$, then $W<G$, so the minimum in
Lemma~\ref{lem:meeting} must use the translated mark. Thus $W$
has residue $[G(p)]=[W(p)]$.
\end{proof}

At birth store $(X,Y,Z)=(X_0,Y_0,Z_0)$ for $T$. On a kept slot take
the union with the previous raw sets. Transmit the last term of
\eqref{eq:tagmid} from the two sources of $X_0$ separately.
In particular it uses the current projection~\eqref{eq:taglow},
without having to project all previously retained raw labels.
A fresh triple for $T$ has constant size by the lemma.
At a leaf use a virtual left child with its one-job or empty pair and
$U=a$, and an empty right child. Both virtual children have empty
public triples.

\subsection{Activation}
For each positive slot $i$ let $\B_i$ be the certificate from $i$ to
$i-1$. At birth compute it by~\eqref{eq:K}--\eqref{eq:J}. On a kept
slot retain all old entries and add the current product contributions.
A separate certificate $\widehat\B_i$ compares the slot before this edit
to the same slot after erasure. Compute it from scratch by the same
product rule on the children's erasure certificates. Here $a,c,d$
in the rule are pre-edit maps and $\bar c$ is the post-erasure right
first map at the \emph{same} slot.

At a visit let $i=k+1$ be the new slot. Set $S_{k+1}=F_{k+1}[p]$.
For each $1\le i\le k$ take the union of three groups of sets.
\begin{enumerate}
\item its previous $S_i$ and its updated raw $X_i$,
\item the middle sets $\widehat O_j$ of the erasure certificates for
$i\le j\le k$,
\item the additions to $\mathcal I(\B_j)$ for $i<j\le k$, and the entire sets
$\mathcal I(\B_{k+1})$ and $S_{k+1}$.
\end{enumerate}
This gives the new $S_i$. The unions involving younger slots take
only logarithmically many batches of additions. Later we bound these
batches and show how to use $X_i$ without scanning it again.

At a kept positive slot drop the clamp, set $W=\max(T,Q_S)$ and
enlarge its public triple by $(S,Y,\blank)$. In particular the
third public set retains only the birth label, if any. Its public first set is now
exactly $S$, since it already was before the edit. These sets satisfy
\eqref{eq:tags} for $W$. Indeed $X\subseteq S$ and $F\le Q_S\le D$.
In fact we have the stronger property
\begin{equation}\label{eq:saturated}
 \text{on each first fiber, either }W=F\text{ throughout or }
 W\ge D\text{ throughout}.
\end{equation}
Outside $S$, $T=F$ by~\eqref{eq:tags}. On $S$, $Q_S=D$.

\begin{lemma}[Inheritance]\label{lem:inherit}
At each vertex, for every $i>1$ the preceding positive slot satisfies
\[
 S_{i-1}\supseteq S_i\cup\mathcal I(\B_i).
\]
\end{lemma}
\begin{proof}
Use induction on edits, and within an edit from children to parents.
For implicit copies the assertion follows from equality and the empty
certificate. The initial row has only one positive slot.
The contributions of the new slot are sent explicitly. For kept
slots the old sets already passed to the predecessor, and the erasure
and younger-slot additions at $i$ also reach $i-1$. It remains to
explain the raw $X_i$.

Consider a current contribution in~\eqref{eq:taglow} at $i$.
A right public first label occurs at the preceding right slot by
induction. A left public first label is likewise present at the preceding
left slot. If its right first projection changes between these slots,
its younger image belongs to $K_r$ by~\eqref{eq:shift}, hence to
$K_i$. Otherwise its projection is the same. Thus every contribution
is either in the updated $X_{i-1}$ or in $\mathcal I(\B_i)$, both included
in the new $S_{i-1}$.

An old raw label of a historical slot was already in $S_i$. For a
previously fresh slot its raw first set was exactly~\eqref{eq:taglow}
on the old children. Apply the same argument before the edit. This
places the label in the old $X_{i-1}$, retained in the updated raw
set, or in the old $\mathcal I(\B_i)$, already in $S_{i-1}$.
The virtual leaves use empty public triples, so the induction starts
there.
\end{proof}

\subsection{Bridging versions}
For a certificate $\B$ between a lower and an upper pair, suppose
$\bar S\supseteq S\cup O$. Then $Q_S\le\bar Q_{\bar S}$. The only
case needing a check is $Q_S=D>\bar F$. If $F=\bar F$ the active
label is inherited, and otherwise~\eqref{eq:inner} activates $\bar F$.
This argument applies both to kept-slot erasures and to adjacent
positive slots. Against slot zero use $Q_S\le D\le\id$.

Two further observations will also be used for erasures. First,
\begin{equation}\label{eq:maskdiff}
 Q_S<\bar Q_{\bar S}\ \Longrightarrow\ Q_S\in K\cup J\cup\bar S .
\end{equation}
For inactive $F$ use~\eqref{eq:shift} if $F$ changes, and use
$\bar S$ otherwise. For active $F$ we have $D<\bar D$, so use
\eqref{eq:extra} unless $D=\bar F$, in which case $\bar F$ must
be active. Second, write
\begin{equation}\label{eq:held}
 B=X\cup Y,\qquad E=Z\cup S .
\end{equation}
Then $Q_S<T$ implies $Q_S\in B$, and $T<Q_S$ implies $T\in E$,
by~\eqref{eq:tags}. Both sets grow on kept slots.

Define $\R=B\cup E$ at a historical slot, and $\R=\blank$ at a
fresh slot or the sentinel. For a temporal edge keep a growing set
$A$ containing the currently strict labels $[W(x)]$ with
$W(x)<\bar W(x)$. Insert just the genuine strict labels as they occur
(see Section~\ref{sec:algorithm}). At virtual jobs use the ordinary
finish set. Maintain a fourth edge set $K_W$ at
each positive slot by including
\begin{equation}\label{eq:wire}
 V[A_l]\cup A_r\cup K\cup J\cup\R_{\rm prev}\cup W[p].
\end{equation}
Here $\R_{\rm prev}$ belongs to the preceding time slot at this
vertex, and $p=\bot$ on kept slots. At birth take exactly this union.
On kept slots retain previous entries as well.

\begin{lemma}\label{lem:chronology}
On an edge from a younger slot to its predecessor, $W\le\bar W$,
and $K_W$ covers the strict rises. During an edit all kept $W$'s
rise weakly. At every positive slot the samples
\[
 F^*\text{ on }K,\qquad D^*\text{ on }\U(\B),\qquad W^*\text{ on }K_W
\]
give exact access to all three maps, starting at the sentinel.
\end{lemma}
\begin{proof}
At the virtual left child of a leaf, use $K_W=K$, the finish residue
for a nonempty birth, empty for an empty birth. Retain both sets on
erasure. All its maps except the identity $D$ are the ordinary gate
or the identity. Since an older view either has the same job or is
empty, the single-leaf rule suffices. The virtual right child always
uses identities and empty sets.

For the inductive step, $T$ rises under either comparison by
monotonicity and the child inequalities. In the temporal comparison
the first two terms of~\eqref{eq:wire} cover these rises by composition.
We have already proved the inequalities for $Q_S$. Removing a clamp
can only raise the response, and the old outputs changed by this
removal belong to $W[p]$, since the gate moves an input only to a
translate of $p$. The upper side of either comparison uses no clamp
at a visited vertex. This proves monotonicity.

On the temporal edge, after removing the lower clamp, consider a
strict rise of the maximum. If the old winning term rises, use the
cover for $T$ or~\eqref{eq:maskdiff}. If it stays fixed and the
other overtakes it, that old value is the smaller term at the upper
slot, hence in its $B$ or $E$. The predecessor is historical, or
is the sentinel where both terms are the identity and no overtaking
is possible. These values are all covered by~\eqref{eq:wire}.
Implicit trailing edges compare identical responses and need no
entries. Finally use~\eqref{eq:overlay} three times, with
\eqref{eq:fallback} for $D$.
\end{proof}

\head{Why copying an edge is safe.}
The rule for an implicit trailing slot copies the preceding state
except for the four edge sets, their samples and $A$, which are empty.
All child edge sets there are empty as well. The predecessor is fresh,
so its $\R$ is empty. Thus all required contributions to the edge
are empty except possibly $W[p]$. That term is needed only to remove
a clamp. There is no clamp change on the copied edge, and at the
first visit all kept slots drop their clamps together. Raw sets still
contain the child projections, with equality in~\eqref{eq:taglow}
for a fresh copy. This establishes the starting conditions for
incremental repairs even on previously omitted slots.

\section{Finding the releases of a response}\label{sec:erase}
On an erasure, the analogue of~\eqref{eq:wire} with the entire new
$\R$ could be very expensive. Many erasures can revisit the same large
set. We need both an efficient search for releases and a sharp bound
on the number passed to a parent. We solve these problems separately.

In this and the next section take a single kept slot at a visited
vertex. Use primes for the new maps and sets. Abbreviate the erasure
certificate $\widehat\B$ to $(K,O,J)$ and write $Q=Q_S$,
$Q'=Q'_{S'}$. Both $T$ and $Q$ rise weakly. For $T=VU$ use the cover
\[
 k=V[\rel(U)]\cup\rel(V),
\]
where $\rel$ denotes the set of actual releases. At a virtual leaf
the gate erasure has the single finish residue as cover if a job
is removed, and an empty cover otherwise. A child that does no work
supplies an empty cover.

\subsection{The selected map}
A cover for $Q\to Q'$ is
\begin{equation}\label{eq:sides}
 L_Q=K\cup O\cup J\cup\nxt F[K]\cup (F'F^*)[K]
       \cup(S'\setminus S)\cup F'[\gain(F^*,S)].
\end{equation}
Indeed if $F(x)$ is inactive and $Q$ rises at $x$, use $K$ if $F$
changes, and $S'\setminus S$ otherwise. For an active input the rise
implies $D<D'$. By~\eqref{eq:exception} we need only deal with
$F(x)<F'(x)=D(x)$, where $F'(x)$ must be active in $S'$.
Put $z=(F')^*(F'(x))$. If $z$ is absent from the old $F^*[S]$,
the last term suffices since $F'(z)=F'(x)$. Otherwise $z=F^*(F(z))$.
If $F(z)<F'(z)$, use $(F'F^*)[K]$. If they are equal, use
$\nxt F[K]$ by the gap property. This proves~\eqref{eq:sides}.
For local queries, $Q^*(y)$ equals $D^*(y)$ if $F(F^*(y))$
is active and $F^*(y)$ otherwise. Indeed, on $(D^*(y),F^*(y)]$
the first value is constant by the same gap argument.
The adjoint of $\gate_{a,b}$ is
$y\mapsto\max\{y,b+P\fl{(y-a)/P}\}$ directly from~\eqref{eq:gate}.
The only scan in the construction of~\eqref{eq:sides} is an ordinary adjoint gain with
cover $F^*[K]$.

\subsection{Overtaking at a maximum}
Here $a,b$ stand for any two lifts rising to $a',b'$, with covers
$k,l$. Let $s\subseteq s'$ cover the smaller outputs of $b$ and $b'$
respectively, in the sense that
$b(x)<a(x)$ implies $b(x)\in s$, and likewise after the change.
Define
\begin{align}
 \cross(a,b)&=\min(a,b)\,b^*,\label{eq:cross}\\
 \pass(a,b;k,l;s)&=k\cup l\cup(ba^*)[k]\cup
      \gain(\cross(a,b),s).\label{eq:pass}
\end{align}
A cover for the motion of $\cross(a,b)$ is
$k\cup l\cup\cross(a,b)[l]$, by the rules for adjoints and products
and the fact that the minimum changes only if an old minimizer rises.
In particular~\eqref{eq:pass} requires one application of
Lemma~\ref{lem:repair}.

\begin{lemma}\label{lem:pass}
If $a'(x)>\max\{a(x),b(x)\}$, the old maximum belongs to
$\pass(a,b;k,l;s)$.
\end{lemma}
\begin{proof}
Put $w=a(x)$, $y=b(x)$. Since $w\in k$ it suffices to treat $w<y$
and $y\notin l$. The end $p=b^*(y)$ of the $y$-fiber is unchanged,
with $b'(p)=b'(x)=y$. In particular $y\in s'$.
If $a(p)>w$, the point $a^*(w)$ lies between $x$ and $p$, so
$b(a^*(w))=y$. Otherwise $a(p)=w$. Now
$\cross(a',b')(y)=y$, since $a'(p)\ge a'(x)>y$.
Unless this is a gain, some $z$ has $\cross(a,b)(z)=y$, using
translation. At $t=b^*(z)$ we have $\min\{a(t),b(t)\}=y$.
We cannot have $b(t)=y$ since that would imply $t\le p$ and
$a(t)\le w$. Hence $a(t)=y$. But $w<y<a'(x)$ implies $t>x$
and $a'(t)>a(t)$, giving $y\in k$.
\end{proof}

Apply the lemma in both orders, using~\eqref{eq:held}. The union
\begin{equation}\label{eq:local}
 W[p]\cup\pass(T,Q;k,L_Q;B)\cup\pass(Q,T;L_Q,k;E)
\end{equation}
covers $W\to W'$. As before, the singleton term covers the removal
of the old clamp. For each residue $y$ in~\eqref{eq:local}, keep it
precisely if
\begin{equation}\label{eq:filter}
 W(W^*(y))=y<W'(W^*(y)).
\end{equation}
Monotonicity of $W'$ shows that this test detects any rise anywhere
in an old fiber. This is how we find $\rel(W)$.

The work to produce and filter~\eqref{eq:local} is linear in
$1+|k|+|L_Q|$, the domain additions and the two scan lengths, in
units of set operations and lift queries. This bound will suffice
for local work. Propagating the same bound through a spatial tree
could lose a constant factor at each level. The next argument
accounts only for the residues surviving~\eqref{eq:filter}.

\section{An additive bound for the maximum}\label{sec:credit}
Write $k$ for the incoming cover of $T$, as above. Our objective
is a bound with coefficient \emph{one} on $|k|$. At a maximum a
single released value $w$ of $T$ could be responsible both for a
rise at level $w$ and for a rise past a higher, unchanged level of
$Q$. We show how to choose which level to charge to $w$. The other
is accounted for by a change of one of three sets local to the vertex.

\subsection{The shape of a child response}
Consider the left child with maps $(a,b,U)$. There is a set of at
most two exceptional residues such that, away from these residues
of $U(x)$,
\begin{equation}\label{eq:child}
 U(x)<b(x)\quad\Longrightarrow\quad
 U(t)=a(x)\quad\text{for all }t\text{ with }a(t)=a(x).
\end{equation}
For a historical child this follows from~\eqref{eq:saturated}
without exceptions. For a fresh child exclude the first and third
sets of its public triple, each of size at most one. If $a(x)<U(x)<b(x)$
the third set applies. Otherwise $U(x)=a(x)$, and any strict rise above
$a$ on the same fiber would put this output in the first set.
Virtual children satisfy~\eqref{eq:child} without exceptions.
The same property holds for the right child.

\begin{lemma}\label{lem:narrow}
There are a lift $g$ and a set $N$ of at most four residues such that
if $F(x)<T(x)<D(x)$ and $T(x)\notin N$, then
\[
 T(x)=g(F(x)),\qquad
 F(t)=F(x)\ \Longrightarrow\ T(t)\le T(x).
\]
The statement holds separately before and after erasure.
\end{lemma}
\begin{proof}
Take $g=Vt_c$ and exclude the right exceptional residues together
with the $V$-image of the left ones. If $T(x)<d(a(x))$,
the gap property gives $c(U(x))=c(a(x))$ since
$c(U(x))\le T(x)$. But $V(U(x))<d(U(x))$ now implies
$V(U(x))=c(U(x))$ by~\eqref{eq:child}, a contradiction.
Thus $T(x)<c(b(x))$. We obtain $U(x)<b(x)$, and hence $U=a(x)$
on the whole $a$-fiber of $x$. Also $c(a(x))<c(b(x))$, giving
$t_c(F(x))=a(x)$ as in Lemma~\ref{lem:book}. For $t\le x$ the
second assertion is automatic. For $t>x$ with $F(t)=F(x)$ we
must have $a(t)=a(x)$, since $a(t)>a(x)$ would give
$a(t)\ge b(x)$ and $F(t)>F(x)$. This proves the claim.
\end{proof}

\subsection{Three sets used only for counting}
Define
\begin{align*}
 \mathcal A&=\{z\in S:z\text{ is attained by }F\},\\
 \cL&=\{z\in\mathcal A:T(Q^*(z))>z\},\\
 \cH&=\{y:\exists t,\ F(t)<Q(t)=y<T(t)\},\\
 \Psi&=10|\mathcal A|+|\cL|+|\cH|.
\end{align*}
As usual these are residues, and witnesses for any chosen lift of a
residue can be obtained by translation. The last set is included in
$Y$ because $F<Q$ forces $Q=D$. Thus $\Psi\le 11|S|+|Y|$.
We use $C^+=C'\setminus C$, $C^-=C\setminus C'$ for any of these
sets, and put
\[
 I=L_Q\cup K\cup\nxt F[K],\qquad
 I_+=I\cup\mathcal A^+ .
\]

\begin{lemma}\label{lem:lost}
We have $\mathcal A^-\subseteq K$, $\cL^-\subseteq I$ and
$\cH^-\subseteq I_+$.
\end{lemma}
\begin{proof}
An old active label stays active, so a loss from $\mathcal A$ requires
an $F$-release. We record two consequences of monotonicity.

First, if $F(i)<z\le F'(i)$ for some $i$ and $z$ was attained by
$F$, then $z\in\nxt F[K]$. Indeed $j=F^*(z-1)$ satisfies $j\ge i$,
$F(j)<z\le F'(j)$, and the next old output is exactly $z$.
In particular
\begin{equation}\label{eq:arrive}
 F(i)<F'(i)\in S'\quad\Longrightarrow\quad F'(i)\in I_+ ,
\end{equation}
since a previously unattained value gives a gain of $\mathcal A$.

Second, for $z\in\mathcal A$,
\begin{equation}\label{eq:skip}
 Q(i)\le z<Q'(i)\quad\Longrightarrow\quad z\in I .
\end{equation}
For equality on the left use $L_Q$. For $Q(i)<z$ we have $F(i)<z$.
If $z\notin\mathcal A'$ use $K$. Otherwise $z$ is still attained
and $F'(i)\ge z$ by the new gap property and $Q'\le D'$. The first
observation applies.

Now take $z\in\cL^-$ still in $\mathcal A'$. Put $i=Q^*(z)$,
so $T'(i)\ge T(i)>z$. We must have $Q'(i)>z$ or $i$ would still
witness membership in $\cL'$ by monotonicity. Use~\eqref{eq:skip}.
For $y\in\cH^-$ take an old witness $i$. We still have $T'(i)>y$.
If $Q'(i)>y$ use $L_Q$. Otherwise $F'(i)=Q'(i)=y$ by loss of the
witness. Since $F'<T'$ at $i$, the updated raw label $F'(i)$
belongs to $X'\subseteq S'$. Use~\eqref{eq:arrive}.
\end{proof}

\subsection{Charging a released value just once}
\begin{lemma}[Additive release bound]\label{lem:unit}
At a kept slot of a visited vertex,
\begin{equation}\label{eq:unit}
 |\rel(W)|+\Psi
 \ \le\ |k|+\Psi'+31\bigl(|L_Q|+|K|+1\bigr).
\end{equation}
\end{lemma}
\begin{proof}
First ignore the old clamp, which costs at most one additional
release. Let
\[
 h(w)=Q(T^*(w)),\qquad
 \phi(w)=
 \begin{cases}
 h(w)&w\in\mathcal A\text{ and }h(w)>w,\\
 w&\text{otherwise}.
 \end{cases}
\]
This rule commutes with translation, so $\phi[k]$ has size at most
$|k|$ even though we need no monotonicity of $\phi$.
Use the old and new witnesses $(g,N)$ and $(g',N')$ of
Lemma~\ref{lem:narrow}. We first allow the set
\[
 C=\phi[k]\cup I_+\cup\cL^+\cup\cH^+\cup h[N].
\]
Fix an input $i$ with a strictly rising maximum.

\head{A winning input rises.}
If $Q(i)$ attains the old maximum and rises, use $L_Q\subseteq C$.
If $w=T(i)\ge Q(i)$ and $T'(i)>w$, then $w\in k$.
If $\phi$ leaves $w$ unchanged, we are done. Otherwise
$w\in\mathcal A$ and $Q(T^*(w))>w$. Thus $Q^*(w)<T^*(w)$
and $T(Q^*(w))\le w$, so $w\notin\cL$.
If $w$ leaves $\mathcal A$ use $K$. If $Q'(i)>w$
use~\eqref{eq:skip}. In the remaining case $Q'(i)\le w<T'(i)$,
so $w\in\cL^+$. This is what allows an incoming release to be
assigned to a different level.

\head{$T$ overtakes $Q$.}
Suppose $w=T(i)<Q(i)=Q'(i)=y<T'(i)$. If $F'(i)=y$, then
$F(i)<F'(i)\in X'\subseteq S'$, giving $y\in I_+$.
Otherwise $y\in\cH'$. A gain is already in $C$, so consider a
witness $t$ for $y\in\cH$. We have
\[
 F(i)<Q(i)=Q(t)=y<T(t),\qquad F(t)<y.
\]
Since $t>i$, the gap property forces $F(t)=F(i)$.
The point $T^*(w)$ lies between $i$ and $t$, giving $h(w)=y$.
If $F(i)<w$, then $F(i)<w<D(i)$ and $T(t)>w$, so $w\in N$
by Lemma~\ref{lem:narrow}. Use $h[N]$.
If $F(i)=w$, the strict inequality $F(i)<Q(i)$ puts $w$ in
$\mathcal A$. We have $w\in k$ and $\phi(w)=y$, as required.

\head{$Q$ overtakes $T$.}
The remaining case is $Q(i)<T(i)=T'(i)=y<Q'(i)$.
Here $Q(i)\in L_Q$. We claim
\[
 F'(i)\in C_*=
 I_+\cup L_Q\cup(z\mapsto\floorof F(z-1))[L_Q].
\]
If $F$ rises at $i$, use~\eqref{eq:arrive} since
$F'(i)\le T'(i)<Q'(i)$ forces activation. If it stays fixed,
$F(i)$ is either $Q(i)$ or the immediately preceding attained
value of $F$ by the gap property. This proves the claim.
Since $F'(i)\le y<D'(i)$, the new shape lemma gives
$y\in C_*\cup g'[C_*]\cup N'$.

These cases exhaust all strict rises, including ties. Allowing one
more for the clamp yields
\[
 |\rel(W)|\le |k|+3|I_+|+4|L_Q|+9+|\cL^+|+|\cH^+|.
\]
By Lemma~\ref{lem:lost} the last two terms sum to at most
$\Delta(|\cL|+|\cH|)+|I|+|I_+|$. Use $|I|\le |L_Q|+2|K|$,
$|I_+|\le |I|+|\mathcal A^+|$ and
$4|\mathcal A^+|\le10(\Delta|\mathcal A|+|K|)$ to
obtain~\eqref{eq:unit}.
\end{proof}

The proof uses both the uniform shape of a corrected child and the
small exceptional sets of an exact child. An unchanged child can be
fresh even when its parent is being corrected. Assuming
\eqref{eq:saturated} for every child in this argument would miss
precisely that situation.

\section{Executing an integer edit}\label{sec:algorithm}
Here is the order of evaluation. This also specifies which sets and
changes need to be available together.

\subsection{Storage}
Keep the current assignment of jobs to addresses, the binary counter and the sparse spatial tree. A spatial
vertex stores a length and a list of slot records. Each record has
\begin{itemize}
\item $\B$, $\U(\B)$, $K_W$, $A$ and the three samples of
Lemma~\ref{lem:chronology},
\item $p$, a flag distinguishing fresh and historical states, $S$,
both triples of Section~\ref{sec:history}, $B,E$ from~\eqref{eq:held}
and $\R$,
\item at leaves, the corresponding virtual job and its edge set.
\end{itemize}
The last item can be stored in a separate list. All maps except
the individual gates are implicit. To access an argument of a stored
triple $(F,D,W)$ fold the overlays over the row prefix at that
argument. For $D$ use the preceding $F,D$ and the newly obtained $F$
in~\eqref{eq:fallback}. Access beyond the stored length uses the
copy rule. An absent subtree has empty rows, so all three maps are
identities. The virtual job records likewise copy only the job, with
an empty edge set.

\subsection{Traversal and messages}
Perform the point assignment on the current jobs. Compute the carry and $k$ of Section~\ref{sec:row}. Start
the spatial traversal at the root with request zero. A call knows
its address range and whether the parent range contained the edit.
Use these tests and the stored row length to decide whether to visit.
At an internal vertex compute the two requests as in
Section~\ref{sec:space} on the \emph{updated} jobs and call the
children. Retain references to the old and new child rows.
A child supplies, for $1\le i\le k$,
\begin{enumerate}
\item its erasure certificate $\widehat\B_i$ and the actual releases
of its $W_i$,
\item the additions to each of $K_i,O_i,J_i,A_i$ and to each
component of its public triple.
\end{enumerate}
A skipped child has empty messages. At a leaf use the virtual factors
of Section~\ref{sec:history}. Clear the virtual job on kept slots
only on a hit to this address, retaining their old edge sets. On a
new slot use the current job, if any, and its finish residue, even
if the visit was due solely to a swallowed batch. The right factor
is always empty. These rules agree with the increasing row of
visible collections at a leaf. In particular, if the job in a new
slot differs from its predecessor, that predecessor is empty.

At a visited vertex do the following work after its children.
\begin{enumerate}
\item For each kept slot obtain the erasure certificate by the
product rule, using child queries and messages. Update the edge
$\B$ and the raw triple by the growing-receiver rule of
Section~\ref{sec:samples}. For $\bar c$ on an edge use the right
child at the preceding slot, with its own erasure message.
At the newborn slot form the edge and raw triple from scratch.
This reads the newborn edges and small public triples of the
children. A skipped child's newborn edge is empty.
\item Collect the activations of Section~\ref{sec:history}, using
the just computed ordinary edge additions and the erasure middle
sets, from youngest to oldest. Compute the new $S$, public triples,
$B,E,\R$ and the formula for $W$ at each slot. A formerly fresh
slot may transfer its entire old raw triple to initialize this
correction. It has constant size. Thereafter only additions are
needed. Use Section~\ref{sec:erase} to compute the releases on the
kept slots.
\item Complete~\eqref{eq:wire} from older to younger. On kept
slots only the additions to the predecessor's $\R$ are needed.
On the newborn slot read the whole predecessor set.
Repair the samples for $F^*$ and $W^*$ by the adjoint rule, and
for $D^*$ by Lemma~\ref{lem:paired}. At birth start with empty
domains. Store the resulting row and return the messages.
\end{enumerate}
The passes need no access to a partially repaired domain in a child.
Preload both child rows and their messages as aligned lists,
using the copy rule for trailing entries. Keep references to the
appropriate prefixes. Carry a cumulative union in the activation
pass. In the last pass carry the predecessor record, its changes
and its releases. Its updated response can be evaluated on the
updated child prefixes with that record's active set and no clamp,
also at the sentinel. No point query recurses down the spatial tree.

\head{Which labels to send.}
For clarity write $W\le B_0$ for the responses at a slot and its
predecessor, and $W'\le B_0'$ for the updated pair. For a proposed
label $y$, take $i=(W')^*(y)$ and test
$W'(i)=y<B_0'(i)$. This is exact by monotonicity of $B_0'$.
At birth filter all of $K_W$. On a kept slot filter just
\[
 \rel(B_0)\ \cup\
 W'\bigl[\gain(W^*,K_W)\cup W^*[\rel(W)]\bigr].
\]
Keep only new labels in the repaired $K_W$. The gain comes from
the same repair as the sample. To see completeness, consider a
new strict label at $i$. If $W$ attained $y$, its last preimage
$j$ satisfies $j\ge i$. Since $y$ had not been sent,
$B_0(j)=y<B_0'(j)$, giving a predecessor release. Otherwise
$i$ occurs in the new adjoint image by Lemma~\ref{lem:chronology}.
If it is absent from the old image, use the gain. If present,
it is the last point of its old fiber and $W(i)<W'(i)$, giving
the last term. This proves that only actual strict labels need
be added to $A$, with the previously specified virtual-leaf
convention. A skipped copy has empty $A$ and $K_W$.

\subsection{Initialization and exactness}
Load the jobs. Construct slot $1$ directly by
the birth rule, with only the sentinel preceding it. Recurse on
a range only if it contains a job, as determined by a successor
query on occupied addresses. Use empty rows for all other ranges.
Empty blocks give the identity for every request, so this convention
is valid even for a nonempty request from the parent.

\begin{lemma}\label{lem:execute}
After initialization and after any sequence of integer assignments
the current root maps evaluated in~\eqref{eq:answer}, with $W$ in
place of $H_0$, give the exact optimum.
\end{lemma}
\begin{proof}
Induct on assignments. In a skipped subtree no address changed,
no request changed and no swallowed batch touched the subtree.
The omitted suffix therefore still gives the required copies.
For visited vertices use spatial induction. The virtual factors
are exact for the visible jobs at each leaf. Composition and
Lemma~\ref{lem:duo} give the correct $F,D$ at every positive slot.
By Lemma~\ref{lem:exact}, the new current slot gives the requested
response since its children are current and have the requests
computed on descent. The assertions about the raw and public
triples, inheritance and monotone comparisons follow from
Lemmas~\ref{lem:tags}, \ref{lem:inherit} and~\ref{lem:chronology}.
The repair and release rules preserve every required inclusion
and every sample, including at the first visit to an omitted slot.
The initial construction is the same induction with no kept slots.
Finally apply Lemmas~\ref{lem:quotients} and~\ref{lem:optimal}.
\end{proof}

\section{Total cost of the spatial tree}\label{sec:cost}
Fix the period $P$ and height $h$. Start with $m$ occupied addresses
and make $t$ assignments. Choose $H\ge10^8$ bounding $h+2$, $\len(P)+2$
and $3\len(t)+1$, where $\len$ is binary length with an extra bit
(and $\len(0)=2$). Count an ordered set operation, an arithmetic
operation or a pointer operation as one elementary operation here.
Section~\ref{sec:machine} prices them. A point query, in either
direction, on a preloaded row or on a fixed formula over such rows
takes $O(H)$ elementary operations, by Section~\ref{sec:duocert}.
We first count items processed, including unsuccessful searches and
all candidates before deduplication.

\subsection{Widths, ages and discarded slots}
At an internal vertex of remaining height $d$ give an assignment
mass $d+1+2H$ on its path, one at an off-path sibling and zero
elsewhere. A leaf has mass $H+1$ if touched and zero otherwise.
Child masses sum to at most the parent's, including when $d=1$.
At virtual children put the mass on the left. Let $w_i$ be the
total mass here of batch $i$, using the initial number of jobs
in the subtree for the baseline. At any time define
\begin{equation}\label{eq:age}
 f_i=\sum_{j>i}w_j,\qquad \sigma_i=w_i+f_i,\qquad
 \eta_i=\sum_{j>i}(2r_j+j)w_j ,
\end{equation}
where $r_j$ is the bit rank. These are younger mass, span and age.
They too dominate the corresponding sums at the children.
We have $f_i\le\eta_i\le Hf_i$, $f_{i-1}=\sigma_i$ for $i>1$,
and $\sum_{j>i}\sigma_j\le\eta_i$ by counting multiplicities.

With $k$ kept slots and direct mass $a$, the newborn width is
$v=a+\sum_{j>k}w_j$. We visit exactly when $v>0$. At each kept
slot $f_i$ increases by $a$ and the age increases by at least
\[
 (k+1)a+\sum_{j>k}(j-k)w_j
       =(k+1)a+\sum_{j>k}\sigma_j .
\]
Indeed a swallowed bit at $j$ gains $j-k$ in rank and moves to
position $k+1$. This pays for the newborn width and the discarded
spans. Throughout any prefix of slot $i$'s lifetime the sum of all
younger final spans, counting also the currently live ones, is at
most $2\eta_i$ by telescoping. The number of visits after birth
is at most $\eta_i$. Globally at one vertex, with direct mass $M$,
\begin{equation}\label{eq:all}
 \sum_{\text{all slots}}\sigma_i^{\rm end}\le w_1+2HM .
\end{equation}
Indeed each mass unit enters at most $H$ births, and contributes to
$f_i$ only for slots already present and kept when that unit arrives.
Lifetimes here and below may be truncated at any prefix.

\subsection{Ordinary maps and activation}
Fix one such lifetime and write $f,\sigma,\eta$ for its terminal
values. For every projection $g[A]$ used in a growing set, the
initial image plus the total number of gains is bounded by
\begin{equation}\label{eq:sumimage}
 |A_{\rm end}|+\sum |E_g|
\end{equation}
by Lemma~\ref{lem:repair}, since an image loss needs an old covered
output. The paired rule can charge another copy of the domain
and the first covers, by applying this same inequality to the
auxiliary first image. We use paired rules only on nonrecursive
sources in the following size recurrences. If a bound at one vertex
is the sum of the child quantities plus $O(u)$ for a mass $u$
dominating the child sum, summing by depth gives $O(Hu)$, including
leaf charges of $O(u)$. When the quantity has a constant bound at
$u=0$, apply this argument to its excess above that constant,
absorbing constants at positive $u$. In particular the coefficient
of each recursive quantity must be one.

\head{Ordinary edges.}
The erasure triple is empty off the path. On the path its three
sizes are $O(1),O(H),O(H^2)$ respectively by
\eqref{eq:K}--\eqref{eq:J}. The number of path hits after birth
is at most $f/H$. In~\eqref{eq:K} the local losses in~\eqref{eq:sumimage}
are at most one per hit. Thus $|K|=O(\sigma)$, including the
virtual-leaf widths. In~\eqref{eq:O} the two recursive terms again
have coefficient one. The last term costs $O(\sigma)$ from $K_r$
and constant first-map covers per hit, also for adjoints. Therefore
$|O|=O(H\sigma)$. In~\eqref{eq:J} the other domains are from
$K_l,K_r,O_r$. Paired projections using $d$ and first-map projections
cost $O(H\sigma)$ in all per vertex, including $O(H^2)$ per hit.
The two recursive terms still have coefficient one. This gives
$|J|=O(H^2\sigma)$, also bounding the total sizes of the images
used to construct the ordinary edge here.

\head{A sharper first-set bound.}
For $i>1$ we need $H|K_i|\le\sigma_i$. A simple charge for every
lost projection at every height would waste a factor $H$. Count as
a miss a label in $\widehat K$ outside the old $K$. At a vertex
count the retained labels of $K$ outside the current right side
of~\eqref{eq:K}. A new such label must be a right miss inside the
old parent $K$, since both child stores grow. A parent miss comes
from a left miss or a right miss \emph{outside} that parent set.
Thus the increase of the outside count plus the number of parent
misses is at most the sum of child misses. At birth the outside
count is zero. Summing over the subtree and lifetime bounds all
outside labels by virtual-leaf misses. Adding the virtual-leaf
birth labels bounds $|K_i|$ by at most one per touched leaf at
birth plus one per subsequent leaf hit. Each costs at least $H$
units of span. This also proves the claim for implicit births.

\head{Activations outside the raw set.}
We claim $|S\setminus X|=O(1+f)$. For a younger edge $j$ write
$M_j=(\bar c\,t_c)[K_r]$ for the local term of~\eqref{eq:O}.
By the sharper bound $|K_j|+|M_j|\le2\sigma_j/H$.
Count only additions to these two sets, including their births,
over the younger lifetimes. By~\eqref{eq:sumimage}, this costs
$O(\eta/H+f)$, since each hit changes the first projections on
at most $H$ positions. The same estimate covers the local
erasure middle terms (one per hit per position). A newborn request
adds at most one per direct touch. On a pure carry with positive
swallowed mass the current request and jobs are unchanged. Its
old fresh label is already inherited at the kept positions.
Here positive mass ensures an actual earlier visit.

These charges suffice. Each remaining erasure middle term is
projected from a child erasure middle set, which is active there
after the edit, so belongs to the updated raw first projection.
Likewise the two nonlocal terms of a younger $O_j$ project into
the raw first projection at $j-1$ by inheritance at the children.
Move such a projection back one edge at a time toward $i$.
It stays a raw first projection or encounters a changing right
first value, hence a $K$ on that edge. If that $K$ label was old,
it was already inherited. Otherwise we counted it. This proves
the claim, allowing one initial label.

In~\eqref{eq:taglow} the sum of child active sizes pays for the
current projection. Obsolete raw first labels cost at most one
per right first erasure by~\eqref{eq:sumimage}. We obtain
$|S|+|X|=O(1+Hf)$ by the unit-coefficient recurrence for $|S|$.
In~\eqref{eq:taghigh} the extra terms cost $O(1+Hf)$ by the
paired rule, including $O(H^2)$ per hit. Recursing on the public
second set therefore gives $|Y|=O(1+H^2 f)$. At $f=0$ all these
sets have constant size.

\subsection{Counting the responses}
\head{Joint support for the first two values.}
Using $Y$ directly in the estimate for $\Psi$ would lose a power
of $H$. For $(a,b,U)$ at a child introduce two proof-only sets
$L_0,D_0$. The first contains the public first set and every
value of $a$ or $b$ strictly below $U$ at the same input.
The second contains every value $a=b<U$. Use $R_0,E_0$ at the
right child $(c,d,V)$. We claim the sum of the two required
sizes at a vertex is $O(1+Hf)$.

First form supports for the raw response. Set
$A_0=c[L_0]\cup R_0$. Call $z\in L_0$ spare if $c(z)\in R_0$ or a
strictly later point of the periodic $L_0$ has the same lifted
$c$-value. Writing $I$ for the spare set gives
$|A_0|+|I|\le|L_0|+|R_0|$ by keeping the last witness for each new
image residue. Put $B_0=d[I\cup D_0]$. The required two sets for
$T=VU$ and the first projection $X_0$ are
\[
 A_0\cup B_0,\qquad E_0\cup(A_0\cap B_0).
\]
Their combined size is at most the sum at the children.

Indeed $ca<VU$ is covered by $A_0$ according as $a<U$ or $a=U$.
If $cb\ge da$ and $cb<VU$, use $b<U$ or $c(b)<V(b)$.
For a strict win by $da$ below $VU$, or when
$ca=\max(cb,da)<VU$, we have $ca=cb$ by the gap property.
If $a=U$, use the right support for $da$ and its second set
for a double value. Otherwise $a<U$. For $U\le b$ we have
$c(U)=ca<V(U)$, making $a$ spare. For $b<U$, either $b>a$ gives
a later witness or $a=b$ gives a second unit in $D_0$.
Thus $da$ belongs to $B_0$ and in the double case also to $A_0$.

Passing to $W$ cannot create a new strict high witness $D<W$,
since $W\le\max(T,D)$. Add to the first support just public
first labels outside $X_0$. These cost $O(1+f)$ by the activation
and obsolete-label bounds. At a fresh slot use the tiny public
triple directly. The unit-coefficient summation proves the claim,
also for the raw support before this last enlargement.

\head{Releases and remaining tags.}
The raw support covers $\cH$ in Section~\ref{sec:credit}.
Thus $\Psi=O(1+Hf)$. The cumulative size of~\eqref{eq:sides}
is $O(Hf)$ by the erasure bounds, monotone growth of $S$ and
\eqref{eq:sumimage} on the adjoint. There are no visits after
birth if $f=0$. Let $r$ count all response releases at the slot
over its lifetime. Summing~\eqref{eq:unit} telescopes the potential
and the two incoming terms have coefficient one, giving
\[
 r\le r_l+r_r+O(Hf),\qquad r=O(H^2 f).
\]
At virtual leaves use one release per hit. The public third set
still has size at most one. In~\eqref{eq:tagmid} the domains hence
cost $O(1+Hf)$, and covers use first releases and right response
releases. Consequently $|Z|=O(1+H^2 f)$ and $|\R|=O(H^2 f)$
since $\R$ is empty on fresh slots.

\head{A short certificate for counting only.}
Omitting $e$ jobs from any word gives a certificate with sizes
at most $e,e,4e$. We need only its existence. For a single omitted
gate $g=\gate_{w,b_0}$ use prefix $(a,b)$ and suffix $(c,d)$.
Then $F=cga$, $\bar F=ca$, $D=\max(ca,cgb,dga)$ and
$\bar D=\max(cb,da)$ by the product law. Take
\[
 K=\{[c(w)]\},\qquad O=(caF^*)[K],\qquad
 J=K\cup\{[d(w)],[d(\floorof a(w))]\}.
\]
A first change requires $ga\ne a$. If $D$ rises and $ga=a$,
then $gb\ne b$. If $cga=cgb$ we have $F\in K$, otherwise the
gap gives $dga\le cgb$ and $D=cgb\in K$. This proves the first
two implications. When $F<ca<D$ at $x$, $a$ is constant up to
$\tip F(x)$. Otherwise $b(x)\le a(\tip F(x))$ gives $cgb\le F$
and $dga\le ca$ by the right gap, impossible. This proves the
claim for $O$. Finally if $D<\bar D$ and $D\ne ca$, a winning
$cgb$ requires $gb\ne b$ (else $ca<cb$ implies $da\le cb$).
A winning $dga$ with $ga\ne a$ gives the second label of $J$.
If $ga=a$ then $a\le gb<b$, so $\floorof a(gb)=a$ and the last
label suffices. Chaining certificates takes unions, adding each
later $K$ also to $J$. For~\eqref{eq:extra}, if the old value
equals the intermediate first value that later changes, this extra
$K$ covers it. For~\eqref{eq:inner} use the last strict first
increase and monotonicity of $D$. The other implications follow
at the first change of the respective coordinate, using an earlier
first change if necessary. This proves the bound.

\head{Sending only witnessed labels.}
At a temporal edge let $p_0$ be the number of currently strict
response labels. The predecessor omits at most $\sigma$ jobs,
by the cumulative versions, including the baseline against the
sentinel. Let $C$ be its first joint support of size
$O(1+H\sigma)$, since its younger mass equals $\sigma$ for a
positive predecessor. Use empty support at the sentinel.
For a strict label of $W<\bar W$ allow the one clamp label.
If $W=F$ use $K$ of the short certificate or $C$ for unchanged
$F$. If $W=D$ use $J$ or $C$, the latter when $D$ stays fixed or
equals $\bar F$. Otherwise $W=T$. If $T$ changes use one of the
two child strict labels, projected as in~\eqref{eq:wire}.
If $T=\bar T<\bar W$, then $\bar F\le\bar T<\bar D$. Equality at
the left uses $C$. In the strict case use the at most four
exceptions of Lemma~\ref{lem:narrow} or the image of $C$ by its
map $g$ for the predecessor. This argument concerns a visited
vertex where the predecessor has no clamp. Implicit equal copies
need nothing. Thus for $\sigma>0$
\[
 p_0\le p_{0,l}+p_{0,r}+5\sigma+2|C|+5 .
\]
At zero span there is no difference. The unit-coefficient sum
gives $p_0=O(H^2\sigma)$. Any previously strict label now obsolete
must have been released by $W$, since the predecessor never goes
down. Thus $|A|\le p_0+r=O(H^2\sigma)$, with the virtual-leaf
singleton covered directly.

Now use~\eqref{eq:wire} just once. The projected domains are the
two $A$'s, and the losses are bounded by right response releases.
The other terms are the ordinary sets, the preceding $\R$ and at
most one label, with empty edge for zero span. Hence
$|K_W|=O(H^2\sigma)$. This last step uses the distinction between
what is sampled and what is sent.

\subsection{From items to elementary operations}
\begin{lemma}\label{lem:integer}
Initialization and $t$ assignments use
$O((m+1)H^4+tH^6)$ elementary operations.
\end{lemma}
\begin{proof}
At each vertex charge $O(H^2\sigma)$ items per slot lifetime.
For a positive birth this covers all initial domains, including
the predecessor's entire $\R$. Implicit slots can use empty edges
and shared references. A zero terminal span needs no construction.
For growing receivers, Lemma~\ref{lem:repair} and the paired bound
\eqref{eq:paired-cost} charge the final domains and images and
the cumulative motion covers already bounded. This includes each
source before union. Likewise the two crossing scans on $B,E$
charge their final sizes and the covers $k,L_Q$. Repair of the
three adjoint samples uses ordinary and response releases and
the paired rule for $D^*$. Filtering $A$ uses those same gains
and releases and the predecessor's releases, also $O(H^2\sigma)$.
Every set addition and every returned message can be read a constant
number of times at the parent. Even copying each younger activation
contribution to all older slots fits in the sum of the allowances
since $K,O$ and their additions cost $O(H\sigma)$ per source slot
and erasure middle sets cost $O(H)$ per hit per slot.

Use a constant number of passes on lists of length at most $H$.
Preloading prefixes, aligning messages and looking up a position
by a linear scan cost at most $O(H^2)$ per visit apart from the
items counted. The short formulas in the scans involve a fixed
number of point queries and adjoints, including adjoints of adjoints,
so one item costs $O(H)$ elementary operations. Each visit has a
positive birth width and generates at most two child tests.
Section~\ref{sec:first} accounts for descent in this allowance,
plus the initial scans. Finally sum~\eqref{eq:all}. At a depth
there are at most $m$ baseline units and $O(Ht)$ direct units.
Over the whole tree this gives $O(Hm+H^3t)$ total span. Multiplying
by $O(H^3)$ and including the root tests proves the lemma.
Nothing in this summation limits how often one address is targeted
or which carry an edit coincides with.
\end{proof}

\section{Reading the first map on descent}\label{sec:first}
The child requests must refer to the updated collection before
its samples have been repaired. Only a constant number of first-map
queries are needed per visited vertex. In order, compute
\[
 y=F(0),\qquad z=F^*(y),\qquad F(z+1),\qquad a(z)
\]
where $a$ is the left first map. Section~\ref{sec:space} gives
the two requests by comparing residues. The following construction
avoids a second dynamic data structure.

At startup scan occupied addresses in the range by successor or
predecessor, applying individual gates forwards and their adjoints
backwards. At an assignment partition the range into the modified
leaf, possibly empty, and the unaffected siblings on the path to
it. If the edit is outside the range use the whole old block.
This partition has at most $h+1$ pieces. Each unaffected piece
uses its old last stored slot, with identity for an absent subtree.
Restricting to the left half works the same way. Apply the maps
in address order for a forward read and the adjoints in reverse
order for a backward read. By composition these give exactly the
four requested values. In particular, swallowing a batch does
not invalidate any piece, since the old rows are still available.

Each old row read takes $O(H)$ elementary operations by the two
overlay passes. Computing the partition by binary midpoints and
performing the reads takes $O(H^2)$ per edited traversal vertex,
even if recomputed for each request. The startup scans read
$O(m(h+1))$ gates in total as each occupied address is used only
constantly often per level. Traversal tests on empty children are
charged to their parents. This is within Lemma~\ref{lem:integer}.

\section{Ordered keys and resizing}\label{sec:labels}
Work for now in one arena beginning with $m$ jobs. Take
\[
 L_m=2+\fl{\log_2(m+1)},\quad
 b=2L_m+4,\quad P=2^{b+3},\quad
 h=\len(P^2),\quad H=10^8 L_m ,
\]
where $\len(z)=2+\fl{\log_2|z|}$ for nonzero integers and
$\len(0)=2$. Use the integer structure for the first $m$ updates
of the arena, if present. The next update will start a new arena.
Only $m$ and the number of updates already seen are required.

\subsection{Tickets and addresses}
Use one sorted alphabet, taking the disjoint ordered sum if the handle
and time alphabets are separate. Each job $(i,\ell,r)$ gives three
tickets ordered lexicographically by the triples
\[
 (i,0,i),\qquad (r,1,i),\qquad (\ell,2,i).
\]
Store a reference to the complete job with each ticket. The handle
ticket permits lookup on deletion. Assign increasing distinct labels
in $[1,4\cdot 2^b]$, and encode the job by the corresponding handle,
start and finish labels $\hat i,\hat\ell,\hat r$. In particular
\[
 \ell_j<r_k\quad\Longleftrightarrow\quad
 \hat\ell_j<\hat r_k
\]
since all finishes precede all starts at an equal time. This also
preserves every weak comparison of a finish with a start. By
Lemma~\ref{lem:full} every subcollection is feasible before encoding
exactly when it is feasible afterwards.

Store the start label at address $P\hat r+\hat i$. The two labels
are below $P$, the address is less than $P^2<2^h$, and address order
refines finish order. The quotient of an occupied address by $P$
supplies the finish. Distinct handles and occurrences with identical
endpoints are supported without any choice of infinitesimal numerical
perturbations.

\subsection{Maintaining labels}
Use a binary tree of height $b$, sharing a single blank record for
all empty subtrees. A subtree of remaining height $d$ has a fixed contiguous
range of $4\cdot 2^d$ labels split equally at its children, and a
ticket capacity
\[
 c_0=4,\qquad c_1=6,\qquad c_{d+2}=2c_d.
\]
Use the first available labels consecutively in sorted order at
each leaf. At every nonempty vertex maintain the size and the
first ticket, as well as a pointer to a packed tree for listing
(Section~\ref{sec:listing}). A leaf points to its tickets and an
internal vertex to its two children. A lookup or single edit routes left
if the right subtree is empty or the key precedes its first ticket,
and right otherwise. This preserves the strict separation of the two sides
even with an empty child.

To build a balanced tree, split the sorted list of $a$ tickets
into lengths $\fl{a/2},\ceil{a/2}$ until reaching leaves.
For $d>0$, $c_d$ is even and $c_d\le 3c_{d-1}/2$.
Thus a build within capacity leaves every proper descendant at most
three quarters full. The initial tree is built this way.
Since $c_b\ge 6(m+1)$ and at most $2m$ jobs are present during
ordinary updates, the root always has room.

Process a deletion down to a leaf. For insertion descend as long
as the chosen child can accommodate the new ticket. If it cannot,
rebuild the current subtree with the new ticket. At a leaf also
use a rebuild. Each rebuild lists all its old tickets as affected,
makes the edit, sorts and constructs the balanced tree on its fixed
label range. Tickets outside it keep their labels. The list, sort
and rebuild for $a$ old tickets use $O((a+1)H^3)$ elementary
operations, including the packed tree.
Indeed there are at most $1+O((a+1)b)$ reached vertices, one
list pass per level suffices to split or concatenate, and merge
sort has logarithmically many levels with linear total splitting
and merging per level. Empty branches terminate immediately.

\begin{lemma}\label{lem:fee}
Give a one-ticket change fee one per descending edge plus $a+1$
at the rebuild. Over $u$ ordinary updates the sum of the three
fees per update, plus one per update, is at most
$\bigl(42(b+1)+1\bigr)u$.
\end{lemma}
\begin{proof}
Let $\Phi$ sum $\max(0,4a-3c_d)$ over vertices, using the local
size $a$. Initially $\Phi=0$, including at the root.
Only the search path can increase the potential, by at most four
per vertex including the root of the rebuild. All proper descendants
of the rebuild have zero new potential. For an internal rebuild one
child was full, so its old contribution $c_{d-1}$ satisfies
$a\le c_d\le 2c_{d-1}$. At a leaf $a\le4$. Hence fee plus
$2\Delta\Phi$ is at most $b+5+8(b+1)\le14(b+1)$ per ticket.
Sum over the three changes and telescope, using nonnegativity.
\end{proof}

\subsection{Updating the integer instance}
Change the three tickets in sequence. Keep the original tree and
the final tree for lookups. From the concatenated affected lists
take the jobs, omitting the handle of the outer update. They are
all present in both trees. First clear their old addresses and,
on deletion, the address of the deleted job. Then install all
their new encodings and, on insertion, that of the new job.
Repetitions are harmless because the clears precede the writes
and repeated writes to one address agree. Every continuing job
omitted on both sides kept all three labels. The final assignments
are therefore exactly the encoded instance, using at most twice
the combined fee (including the extra unit) in integer assignments.
This includes changes of start labels even if the address stays
fixed. We report only after the whole sequence.

For $u\le m$ we have $t\le 2(42(b+1)+1)u$ integer assignments.
Consequently $h=4L_m+16$, and $3\len(m+t)+1\le H$.
For example, $42(b+1)+1\le H$, and the binary length of
$(1+2H)(m+1)$ is at most $\len(1+2H)+L_m$.
Thus all counter and depth assumptions in the preceding analysis
hold with the chosen $H$. Initial ticket sorting and construction,
three lookups per job to form the initial assignment, ongoing lookups
and the integer structure together cost
$O((m+1)H^4+uH^7)$ elementary operations by
Lemma~\ref{lem:integer}. Indeed each unit of ticket fee also
covers $O(H^3)$ elementary operations for the rebuild, path
copies, sorting and lookups. Even computing capacities and powers
by $O(H)$ steps per visited ticket vertex fits this allowance.

\subsection{Listing a solution}\label{sec:listing}

The ticket tree uses a large address range and can have long paths
with only one nonempty child per vertex. A second tree on the same
sequence lets us bound the listing time even when almost every job
is selected.

\head{Packing the tickets.}
At each vertex of the ticket tree keep a reference to a persistent
2--3 tree of its tickets in order. Each nonempty ticket leaf supplies
one page of at most four tickets. An empty tree is a single empty
page. All other trees have only nonempty pages. The rank of a page
is zero and all children of a branch have the same rank, one less
than their parent's. At each node store the rank and the largest
start among the jobs whose \emph{finish} tickets lie below it.
Use null if there are none. The stored maximum takes one local
scan at a page and one or two comparisons of child maxima at a
branch, allowing for null.

To assemble a ticket vertex, concatenate its children's packed
trees. An empty argument contributes nothing and a pair of nonempty
trees of equal rank gives a binary branch. For unequal ranks suppose
the left tree is taller. Recurse into its last child and put the
result there if the child's rank is preserved. If its rank grows,
the result has exactly two children of the old rank. Replace the
last child by those two children. A branch with three children
now fits. In the four-child case group the four children in order
into two binary branches under a new binary root. This includes
reusing the two-child result as the second branch. For a taller
right tree use the first child and reverse the roles. By induction
the concatenation preserves order and equal depths. The new rank
is either the larger old rank or one higher, with a binary root in
the latter case. Thus the rank never exceeds the remaining height
of the ticket vertex. The join follows a single path, changing
$O(b+1)$ records. This is a linear factor in $H$ per ticket
vertex rebuilt or copied. It is covered by the preceding fee analysis,
including at initial construction and on renewal.

\head{The traversal.}
Maintain the two availability times, initially at a formal bottom,
a stack initially holding the root of the packed tree, and an empty
list. At a popped node skip the subtree if its maximum is null or
earlier than both times. At any other branch push the children in
reverse order. At any other page scan just its finish tickets in
order, using~\eqref{eq:greedy} and prepending each accepted occurrence
to the list. The answer is in reverse greedy order.

\begin{lemma}\label{lem:list}
With $s$ live jobs the traversal lists an optimal subset of size $a$.
The number of visits plus one is at most $12\Lambda(s,a)$.
\end{lemma}
\begin{proof}
Every job occurs exactly once as a finish ticket. These tickets
appear in nondecreasing finish order. In a skipped subtree no job
can be the first one accepted. Its scan leaves both availability
times and the answer list unchanged. Thus the traversal selects
exactly the greedy jobs, optimal by Lemma~\ref{lem:optimal}.

Each expanded branch has a finish ticket whose job fits at the time
the branch is popped. That job is accepted unless some earlier job
in the subtree was accepted. Hence every expanded branch has a selected
descendant. In the bottom $d=d(s,a)$ generations of branches, of
ranks $1$ through $d$, at most $ad$ branches can expand, by charging
ancestors of the selected jobs.

If the root has rank at least $d$, each subtree rooted at rank $d$
has at least $2^d$ nonempty pages. These subtrees are disjoint.
Above them there are fewer branches than there are such subtrees,
since the degrees are at least two. If the root is lower, there
are no higher branches. The number of expansions above rank $d$
is thus at most $3s/2^d\le 3(a+1)$, since there are $3s$ tickets
and $s/(a+1)<2^d$. The empty tree also satisfies this bound.
A branch adds at most three visits, so visits plus one are at most
\[
 2+3(ad+3(a+1))\le12(1+ad).
\]
\end{proof}

A stack entry holds just a pointer. Store a null first child field
at a page and a null middle field at a binary branch. Thus a visit
uses only a bounded number of pointer operations, symbol comparisons
and operations on small tags. In particular it does no arithmetic
on ranks or sizes. The traversal takes constant work per visit in
Section~\ref{sec:machine}. It leaves the state intact and uses a
separate temporary arena, which can be discarded after delivery.

\subsection{Renewal}
On update $m+1$ traverse the ticket tree, taking just the handle
tickets, and apply the update to the resulting list. This costs
$O((m+1)H^2)$ elementary operations since the current size is at most $2m$.
Export the updated list of size $m'\le 2m+1$ and initialize
on it. Retire the old arena. For $m=0$ this simply restarts on the
first update. Each completed arena has $m+1$ updates to pay for
its work, including export. The initialization in the next arena
can also be charged to those updates since $m'+1\le2(m+1)$.
For a final incomplete arena charge its initial-size term to the
preceding completed arena, or to the original input if it is the
first arena. Each completed arena receives only a constant number
of such charges. All $L_m$ are at most $L$ in Theorem~\ref{thm:main}.
This accounts even for histories of unbounded length with bounded
live size. At most two arenas need coexist, and each has accumulated
$O((n+1)L^7)$ elementary operations. No garbage collection within an arena
is needed.

\section{Programs and costs}\label{sec:machine}
We make the model explicit, in part to distinguish the searches
in the algorithm from the considerably larger objects used to
analyze them.

\subsection{The first-order machine}
A value is null, a signed binary integer, an opaque symbol, a pair
of values or a binary trie. Values are immutable and referenced by
pointers. A stored symbol is one atom, with constant-time comparison
and copying, including copying into a new arena. All other operations
on a symbol are structural, such as placing it in a pair. There is
no symbol literal or numerical conversion.

A program has one argument and one result. Every primitive below
charges for its result, with references shared in constant time.
\begin{itemize}
\item Copying, returning null, testing for null, either projection,
comparing two symbols by $\le$, or returning an empty trie costs one.
A signed literal $z$ costs $\len(z)$. The operations $+,-,\times$,
Euclidean quotient and remainder, and numerical $\le$ on $x,y$
cost $\max(b,\fl{b^2/w})$ each for $b=\len(x)+\len(y)$. Tests return numerical bits.
\item A pair of subprograms on the same argument, their sequential
composition, and branching on a test each cost one plus the sum of
the executions actually made. For a branch these are the test and
the selected arm.
\item A loop body returns a bit and a value. Pay one plus the body
cost per iteration, using the value as the next argument on a one
and returning it on a zero. A recursive program with one or two
children pays one plus a test and, at a terminal, its base routine.
At a nonterminal it pays one plus the test, the routine preparing
the child arguments, the sum of all child costs and the routine
combining their results with the input. Calls have ordinary
sequential costs, including when two subproblems coincide.
\end{itemize}

\head{Tries.}
For a positive integer $u$ let $a=\fl{\log_2 u}$.
Encode $u$ by $1^a0$ followed by its last $a$ binary digits in
most-significant-first order. For $z\ge0$ prepend a one to the code
of $z+1$. For $z<0$ prepend a zero to the bitwise complement of
the code of $-z$. These strings are prefix-free and preserve order.
Indeed for positive arguments the unary lengths decide different
lengths, the equal-length suffixes decide all remaining comparisons,
and complement reverses order. The path length is at most $2\len(z)$.
It can be constructed in linear bit work by scanning the digits,
including the increment for a nonnegative key.

Each branch stores references to its two children and its two
extreme occupied entries, possibly absent. An entry stores the
key, its path and a value. Null as a value means removal. A read
or path-copying write pays $8\len(z)$ plus the path length plus
one, including steps through absent nodes. Recompute each copied
node's extrema from its children. To seek the first key in $[l,r]$,
follow the path of $l$. When returning from a zero edge with no
result, use the least entry of the one sibling if present. This
is the least key at least $l$, by lexicographic order. Check it
against $r$. Dually start from $r$ to seek the last key.
Charge $8(\len(l)+\len(r))$ plus the starting path length plus one,
and, if a candidate was found, one plus the common prefix length
with the far bound. This accounts for the far comparison even
when the candidate is outside the range. All searches are inclusive.

A residue set uses a trie with a fixed non-null marker, and a sample
uses a trie with numerical values. Iterate a finite set in a known
range by searching from the lower bound, then from each answer plus
one. In particular, constructing a list from a set of $a$ keys takes
$a+1$ searches. For union or difference with a batch of additions,
index the additions or process them one at a time, looking up old
memberships. All large domains retained between edits are accessible
by reference. If a previously empty branch is entered, a constant
empty record suffices. The sets appearing in the mathematical
definition of image gains and the counts of lost entries are never
materialized by a scan of an unchanged large domain.

\subsection{Lengths, calls and space}
All addresses, labels, powers of two through $2^h$, ranks and
list counts have $O(H)$ bits. For the lift queries, at a vertex
of height $d$ every stored map is between $x-2^dP$ and $x$.
This follows first for $F$ by counting gates, then for $D,W$ from
$F\le D,W\le\id$. The bound for $W$ follows inductively from
$F C_p=F$ and $C_p\le\id$. An adjoint of a map with displacement at
most $b_0$ has displacement at most $b_0$ in the opposite direction
for a map below the identity. More generally an absolute displacement
bound holds for its adjoint as well. Composition adds bounds, and
minimum and maximum take at most the larger bound. The fixed
projections and translations by one have the same type of
bound. A sample stores a representative and the first preimage
in its lifted fiber, so its values have $O(H)$ bits. Lookups
shift query and answer together. At most $O(H)$ such displacements
need be added in any row or descent read, and even a startup
scan of all jobs adds at most $2^h$ gate displacements.
A fixed expression on these numbers, including gate and turn
arithmetic, uses $O(H)$ bits. Set iteration restarts from an
actual key or fiber boundary. No long loop successively multiplies
an accumulated value except to form bounded powers of two.
This bounds intermediate lengths as well as the stored integers.

Since $H=O(L)$ in every arena, for $w\le L$ all the elementary
operations cost $O(L^2/w)$ each. In particular a nondiscounted
$O(L)$ trie traversal fits even at $w=L$. This is a pricing
convention on one fixed program. To interpret the upper bound on
a word RAM, allow $O(L)$-bit addresses and enough bits to operate
on $w$-bit limbs. Even bitwise shift-and-add multiplication or
binary long division uses $O(b\ceil{b/w})$ limb operations for
$b$ input bits. Sign handling and adjustment to Euclidean remainder
cost $O(b)$. Thus a constant factor of extra word width for addresses
and carries suffices, with opaque symbols still unit cost. The
formal result concerns the specified instruction charges.

\head{Input and output.}
An occurrence is given by a triple of symbols. Lists are linked
pairs ending in null. Edits are a tagged occurrence or a tagged
handle. The initializer takes just the list. The update takes just
the state and the edit, returning either a tagged new state or a
tagged list to initialize on. A state contains its count as its
right component. The count report is the right projection. The listing
program also takes just the state.
For an input list of length $u$ charge $16L(u+1)$ for delivery,
also on renewal. Use $16L$ for each edit input and each count output.
For a separate listing of $a$ jobs charge $32(a+1)$ for copying
the answer. Each listed job consists of just three opaque symbols
and a bounded number of tags and pointers. The count is delivered
separately with room to copy its digits.
Here $L$ is used to assess costs only. One
may copy the exported list into disjoint storage, so no state of
the new arena relies on a discarded pointer.

The space charge adds up all work since the current arena was opened,
including temporary computation and count reports. At a renewal it checks
the sum of the old charge, the update, the complete next opening
and the report before continuing with only the new charge.
A constant times this charge bounds pointer records and digits,
including the call stack. Each step creates only a constant number
of fixed fields or the digits and nodes already charged for that
operation. Working memory excludes client storage of the delivered
outputs. The fixed finite program is independent of the input.
Pointers and the constant-size fields of a record can be realized
with $O(\log n)$-bit addresses for the stated space bound.
The model does not charge for comparing the internal representations
of external symbols. If those comparisons are costly their costs
must be included separately.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The labels preserve feasibility and every integer assignment is legal
for Lemma~\ref{lem:execute}. Renewal exports exactly the updated
collection up to order. Therefore every cached count is the maximum
for the input then present. The first arena opens in
$O((m+1)L^4)$ elementary operations. Summing as in
Section~\ref{sec:labels}, the total through $q$ edits including
exports and all openings is $O((m+1)L^4+qL^7)$.
Each live arena has $O((n+1)L^7)$ accumulated operations.
Multiply by $O(L^2/w)$ and include the delivery charges, whose
total for inputs and counts is $O((m+1+q)L)$ and which cost
$O((n+1)L)$ in any live arena. This gives all three bounds.
Lemma~\ref{lem:list} gives
the listing bound, including its temporary storage, since
each visit has constant cost and $32(a+1)\le32\Lambda(s,a)$.
The programs depend only on the current input and state, and the
bounds hold on every legal finite history. This includes each prefix
generated by adaptive updates.
\end{proof}

\section{Formal verification and checks}\label{sec:formal}
The accompanying Lean~4 project uses the standard toolchain libraries.
The independent statement in \lean{Challenge.lean} defines the
problem by counting coverage of half-open intervals. A maximum
must be attained by a sublist and must bound \emph{all} feasible
sublists. It gives no greedy characterization to the solution.
The three declarations proved in \lean{Solution.lean} are
\lean{Two.two_machines}, \lean{Two.execution_unique} and
\lean{Two.dynamic_two_machines}. The last one has the form
\[
 \exists\, A\ k\ C,\quad \forall\,\alpha,\quad
 \text{\lean{Two.Ordered.SchedulesOnline}}\ \alpha\ A\ k\ C ,
\]
where $\alpha$ ranges over decidably linearly ordered alphabets.
The witness is the closed definition \lean{Two.scheduler}.
In particular \lean{Two.Ordered.implemented} fixes this program
and both constants before quantifying over alphabets and histories.
The trace checks each update
on its own state and request. At a renewal the exported list must
be the program output and a permutation of the reference list
after the edit. A permutation is allowed because the input to
initialization may have any order. At each state the listing
program must also emit a permutation of a feasible sublist with
length exactly the reported optimum.

An intermediate proof uses natural number indices for the symbols.
For any finite history let $S$ be a list containing all symbols
in the initial data and requests. Rank $x$ by the number of entries
of $S$ at most $x$. On the support of $S$ this preserves and reflects
weak and strict comparison, even with repetitions. Depth at a
time $t$ agrees with depth at its rank. Conversely, an integer cut
either precedes all the ranks or agrees on $S$ with a cut at the
largest rank below or at the cut. In the first case depth is zero.
Thus feasibility in the two representations is equivalent.
Permutations, sublists and handle operations transport as well.

The proof relates values using these ranks on symbols, identical
integers, pairs of related values, and identical trie structures
with related contents. Induction on the execution rules lifts
a run on ranks to one on the original symbols at exactly the same
cost. At a renewal or listing, injectivity on the support recovers
the actual output occurrences. The program never sees $S$ or the
ranks. It constructs the labels of Section~\ref{sec:labels} online.
Execution uniqueness precludes dependence on a future choice of
support.

\head{From the mathematics to code.}
Table~\ref{tab:lean} gives entry points, with paths relative to
\lean{lean/Two/}. Large mathematical objects such as a whole tree
of versions and all the functions represented by a sample occur
in the specifications of intermediate routines. Compilation uses
a type \lean{Machine.Work}. For a family indexed by $i$, it contains
one finite first-order program and a proof that for some fixed
coefficient $c$ its scaled work on each encoded input is at most
$c D_i^{\delta+2} m_i$. Here $D_i\ge2$ is a size parameter,
$\delta$ is an explicit degree and $m_i$ a proved budget.
The scaled semantics charges $\mu=D_i$ for a structural step,
$\mu b$ for a length-$b$ literal or dictionary access up to fixed
factors, and $b(\mu+b)$ for arithmetic on $b$ operand digits.
Neither index nor budget is an argument to the code. Recursive
combinators require the sum of the child budgets plus a positive
local allowance to fit the parent budget, with unchanged size
parameter across the recursive calls. Thus the exponent covering
the local routines suffices at all depths. Charged loops and folds
likewise sum the individual budgets. The proofs also bound the
lengths of the arithmetic operands. The listing proof takes
$D_i=2$ for all inputs, so the factor in its visit bound is a
constant. The proof of \lean{Campus.listing_cost} uses
\lean{Output.visits_bound} and charges for delivery. In
\lean{listingSize}, natural division rounds down before the
binary logarithm and the logarithm at zero is defined to be zero.
This gives precisely $\Lambda$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Argument & Selected modules\\
\midrule
Greedy, schedules and lifted actions & \lean{Greedy}, \lean{Timeline}, \lean{Lift}, \lean{Action}\\
Static tables and join & \lean{Block}\\
Samples and descent & \lean{Repair}, \lean{Frontier/Mirrors}, \lean{Frontier/Probe}\\
Strict temporal labels & \lean{Frontier/OneErase}, \lean{Frontier/Thin}, \lean{Frontier/Witness}\\
Two-map product and repairs & \lean{Frontier/Coupled}, \lean{Frontier/Damage}\\
Correction and crossings & \lean{Frontier/ActiveChange}, \lean{Frontier/BothCross}\\
Unit coefficient & \lean{Frontier/CreditSum}, \lean{Frontier/StrictRelease}\\
Time and spatial accounting & \lean{Frontier/Ledger}, \lean{Frontier/GroveCost}\\
Labels and history & \lean{Frontier/Transfer}, \lean{Frontier/CampusTrace}\\
Programs and simulation & \lean{Cost}, \lean{Recurse}, \lean{Cache}, \lean{Simulation}\\
Packed sequence & \lean{Listing/Rope}, \lean{Listing/Join}, \lean{Frontier/Books}\\
Listing & \lean{Listing/Select}, \lean{Listing/Visits}, \lean{Listing/Traversal}\\
Ordered alphabets & \lean{RankDepth}, \lean{ReplayRanks}, \lean{RankTrace}\\
Concrete execution & \lean{Implementation}, \lean{Interpreter}, \lean{Driver}\\
\bottomrule
\end{tabular}
\caption{Locations in the formal proof. The namespace prefix is \lean{Two}.}
\label{tab:lean}
\end{table}

For Corollary~\ref{cor:table}, \lean{Block.table_length} and
\lean{Block.join_eq} give the size and the join law.
\lean{Block.resume} and \lean{Block.maximum} give resumed execution
and optimality from zero. These auxiliary functional results use
simple list scans. The linear scan optimization for sorted tables
is separate from the verified dynamic time bound.

Lean uses differences of potentials for the local accounting.
The additive bound~\eqref{eq:unit} is \lean{Lamp.Raises.strictRate}.
Each time slot accumulates a bound on releases and on the sizes of
the images used in repairs. One spatial row also carries a multiple
of the age of slot~$1$ to cover the removal of all smaller batches.
This is the incremental version of the lifetime sums in
Section~\ref{sec:cost}. The integer budget in \lean{Grove.Good.bound}
is $10^{360}(Hm+H^3t)$ for $t$ assignments. More precisely,
\lean{Grove.cost} uses the assignment count plus six times the
accumulated credits divided by $H^2$ with rounding down.
The division trades two powers for a degree-three implementation
budget, since processing one item requires only degree one and
a full visit allowance covers at least $H^2$ items. The explicit
degree-three scale costs $O(L^5)$ before division by $w$.
The ticket fees contribute a further factor $O(H)$ on edits
only. The large numerical coefficient in this budget illustrates
why the theorem concerns asymptotic costs.

The implementation proof first uses an extensional dictionary
semantics. Scaled charges can be raised from $\mu$ to $\mu'\ge\mu$
with factor $\mu'/\mu$ by inspection of each rule. In particular
one can use a common scale of order $L$ dominating $w$.
\lean{RAM.simulate} executes the same instructions on finite
tries. For $j\le\min(\mu,w)$ it bounds $j$ times the actual
charge by 16 times the scaled charge, since $j$ times the
arithmetic price is at most $b(\mu+b)$ and the trie paths have
linear cost. Use $j=w$ for updates and $j=1$ for listing.
The final statement uses only
the finite version. A total interpreter with a recursion guard
gives another view of this semantics. Every execution of work $t$
can be replayed at any guard greater than $t$, and every successful
interpretation gives an execution. In particular
\lean{Ordered.Driver.verified} gives the initial answer, all
subsequent answers in order and the resource bounds for the
interpreter at a sufficient guard. It runs both the count and
the listing at every state, separately bounding the extra time
and scratch space. This guard and the diagnostic log are outside
the four programs.

\head{Finite tests.}
A separate Python implementation checks the algebra and the sparse
repairs. On the ten intervals with endpoints in $\{0,\ldots,4\}$,
we tested all $8{,}008$ multisets through size six, enumerating
$397{,}825$ subsets by depth and checking $255{,}255$ ordered pairs
of input residues. On four named handles with endpoints in
$\{0,\ldots,3\}$ a single closed walk uses every legal directed
edit once, giving $16{,}464$ updates. We checked the current optimum
by subset enumeration and every root residue after each edit.
Each multiset and each state on this walk also has a listing test
checking membership, distinct handles, depth, size and the visit
bound. On $3{,}603$ blocks we tested both ways to join three
sorted tables, checking the action on $375{,}363$ input pairs
against direct scans. Other tests recompute historical responses
and exercise repeated relabeling and renewal. These finite tests are separate
from the proof of the programs and their costs.

\section{Limitations}
The bounds are asymptotic. The uniform compiler puts a high price
on repeated computations. For example, in a diagnostic simulation
of the emitted program, starting with $[0,3)$ and $[1,4)$ with
handles 3 and 4, inserting $[2,5)$ with handle 5 returned two and
cost about $2.94\cdot10^{10}$ width-one units including the projection
and excluding external delivery. Memoization let the simulator
add a repeated charge without doing the physical work again.
This measurement on a tiny example says little about the
asymptotic exponent. Reducing the constants and exponents remains open. We provide a count and an optional list of
occurrences. We do not bound changes in the selected set, maintain a
persistent assignment of jobs to machines, or give worst-case updates. The two-coordinate argument uses
a single additional trajectory and the one-erasure envelope. We
have no corresponding release bound for three machines or for
weighted objectives.

\end{document}